\documentclass[11pt,a4paper,twoside]{article}
\usepackage[inner=27mm,outer=27mm,top=27mm,bottom=27mm,headheight=15pt,headsep=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{newtxtext}
\usepackage{amsmath,amsthm}
\usepackage{newtxmath}
\usepackage{microtype}
\usepackage[bottom]{footmisc}
\usepackage{fancyhdr}
\usepackage[unicode,hidelinks,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage{bookmark}
\newcommand{\paperkeywords}{Liouville function, logarithmically averaged Chowla conjecture,
  polynomial nilsequences, Host--Kra factors, logarithmic Furstenberg systems}
\hypersetup{
  pdfauthor={Hsienliang Chung},
  pdftitle={Host--Kra Orthogonality and Local Nilsequence Uniformity for the Liouville Function},
  pdfsubject={Logarithmic Furstenberg systems and correlations of the Liouville function},
  pdfkeywords={\paperkeywords}
}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\cM}{\mathcal M}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\Flog}{\mathfrak F_{\log}(\lambda)}
\newcommand{\HK}[1]{\mathrm{HK}_{#1}}
\newcommand{\Unorm}[2]{\lVert #1\rVert_{U^{#2}(\eta)}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\allowdisplaybreaks[1]
\title{Host--Kra Orthogonality and Local Nilsequence Uniformity\\
for the Liouville Function}
\author{Hsienliang Chung}
\date{December 16, 2026}
\newcommand{\papermsc}{11N37, 37A44, 11B30.}

\makeatletter
\renewcommand{\footnoterule}{%
  \kern-3pt\hrule width .14\columnwidth height .4pt\kern2.6pt}
\newcommand{\paperinfo}{%
  \begingroup
    \renewcommand{\thefootnote}{}%
    \long\def\@makefntext##1{\parindent 1.15em\relax\indent##1}%
    \footnotetext{%
      \textit{Date:} \@date.\par
      \textit{2020 Mathematics Subject Classification.}\enspace\papermsc\par
      \textit{Key words and phrases.}\enspace\paperkeywords.}%
  \endgroup}
\renewcommand{\maketitle}{%
  \thispagestyle{plain}%
  \begingroup
    \centering
    {\fontsize{14}{16}\selectfont\bfseries\@title\par}
    \vskip 1.55em
    {\large\@author\par}
  \endgroup
  \paperinfo
  \vskip 1.5em}
\renewenvironment{abstract}{%
  \small
  \list{}{\leftmargin .083\textwidth \rightmargin\leftmargin
    \parsep\z@ \topsep\z@ \partopsep\z@}%
  \item[]\textsc{Abstract.}\enspace\ignorespaces
}{\endlist\medskip}
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {3.5ex \@plus 1ex \@minus .2ex}{1.5ex \@plus .2ex}%
  {\centering\normalfont\large\scshape}}
\renewcommand{\@seccntformat}[1]{\csname the#1\endcsname.\enspace}
\makeatother

\begin{document}
\pdfbookmark[0]{Host--Kra orthogonality and local nilsequence uniformity}{paper}
\maketitle
\begin{abstract}
We prove that on almost every ergodic component of every logarithmic
Furstenberg system of the Liouville function, the zeroth coordinate
is orthogonal to all Host--Kra factors. We deduce that the logarithmic
average over $[1,N]$ of the product of any fixed number of distinct
translates of the Liouville function tends to zero. Equivalently,
the logarithmic empirical measures converge to the fair Bernoulli
measure. We obtain the orthogonality from a local uniformity theorem
in which the polynomial orbit on a fixed nilmanifold can be chosen
separately on each aligned block of dyadic length. The argument
allows an exceptional real zero of a Dirichlet $L$-function.
\end{abstract}

\section{Introduction}\label{sec:intro}
Let $\lambda(n)=(-1)^{\Omega(n)}$, where $\Omega(n)$ counts prime
factors with multiplicity. Choose $n$ from $[N]=\{1,\ldots,N\}$ with
probability proportional to $1/n$. We study the joint distribution of
the signs $\lambda(n+h)$ at finitely many fixed shifts $h$.

Chowla's conjecture \cite{Chowla} predicts cancellation in the ordinary
mean of a product of distinct translates of $\lambda$. For logarithmic
averages, Tao \cite{TaoTwo} proved the two-point case. Tao and
Ter\"av\"ainen proved the odd-order cases
\cite[Corollary~1.8]{TTstructure} and gave a second proof
in \cite[Theorem~1.1]{TT}. We prove that for logarithmic averages
over $[N]$ the limiting signs are independent and each sign has
probability $1/2$.

The relation $\lambda(pn)=-\lambda(n)$ holds for every prime $p$.
We use it to pass from a short interval to a longer one, where a test
initially prescribes values only at multiples of $p$. Two issues arise.
The extensions from different progressions must be compared in mean
square. Also, a real zero $\beta$ close to $1$ of a Dirichlet
$L$-function can give a pole in a twisted Dirichlet series for
$\lambda$. We allow such a zero. The correction that removes the pole
preserves the prime relation in the averaged form needed for the
passage to longer intervals.

\subsection{Logarithmic Furstenberg systems}
Put $\N=\{1,2,\ldots\}$ and give $Y=\{-1,1\}^{\Z}$ the product topology
and its Borel $\sigma$-algebra $\mathcal B_Y$. Write $S$ for the
invertible left shift and $a$ for the zeroth coordinate function, so that
\[
              (Sy)(j)=y(j+1),\qquad a(y)=y(0).
\]
Set $\lambda(m)=1$ for $m\le0$ and write $y_\lambda=(\lambda(j))_{j\in\Z}$. Put
\[
 h_N=\sum_{n=1}^N\frac1n,\qquad
 \nu_N=\frac1{h_N}\sum_{n=1}^N\frac{\delta_{S^ny_\lambda}}n .
\]
Here $\delta_y$ denotes the point mass at $y$. The choice of the
coordinates of $y_\lambda$ at nonpositive integers has no effect
on any limiting cylinder probability.

Denote by $\cM(Y,S)$ the set of $S$-invariant Borel probability
measures on $Y$ and by $\cM^e(Y,S)$ its subset of ergodic measures.
The set $\Flog$ of weak-$*$ limit points of $(\nu_N)$ is nonempty
and compact. Each limit point is invariant, since translating the
weights by one changes the integral of a function bounded by one
by at most $2/h_N$. For $\nu\in\Flog$ we call
$(Y,\mathcal B_Y,\nu,S)$ a \emph{logarithmic Furstenberg system}
of $\lambda$. Its ergodic decomposition is denoted by
\[
                 \nu=\int_{\cM^e(Y,S)}\eta\,d\tau_\nu(\eta).
\]

For $\eta\in\cM^e(Y,S)$ write $\cZ_s(\eta)$ for its Host--Kra
factor of order $s$, regarded as an invariant sub-$\sigma$-algebra
modulo null sets. We identify functions on a factor with their
pullbacks to $Y$. The factor $\cZ_0(\eta)$ is trivial and
$\cZ_1(\eta)$ is the Kronecker factor. By Host and Kra
\cite[Corollary~4.4, (14), \S4.6 and Theorem~10.1]{HK}, these
factors increase with $s$ and, for $s\ge1$, $\cZ_s(\eta)$ is an inverse
limit of ergodic nilsystems of step at most $s$. Put
$\cZ_\infty(\eta)=\bigvee_{s\ge1}\cZ_s(\eta)$.

Frantzikinakis and Host \cite[Theorem~1.6]{FHLog} showed that a
Furstenberg system of $\lambda$ is a factor of a system whose ergodic
components are direct products of infinite-step nilsystems and
Bernoulli systems. We determine the projection of the coordinate
function $a$ on the nilfactors of the components of $\nu$ itself.

\begin{theorem}\label{thm:hk}
Let $\nu\in\Flog$. For $\tau_\nu$-almost every $\eta$ we have
\[
                  \E_\eta(a\mid\cZ_\infty(\eta))=0 .
\]
Equivalently, for $\tau_\nu$-almost every $\eta$ we have
$\Unorm{a}{r}=0$ for every integer $r\ge1$.
\end{theorem}

\subsection{Local uniformity for polynomial nilsequences}
Tao \cite[Theorem~1.8 and Remark~1.9]{TaoEquiv} proved the equivalence
of the logarithmically averaged Chowla conjecture and logarithmically
averaged local Gowers uniformity of all orders. Matom\"aki,
Radziwi\l{}\l{}, Tao, Ter\"av\"ainen and Ziegler
\cite[Corollary~1.6 and Proposition~1.7]{MRTTZ} proved average
Gowers uniformity for $\lambda$ on intervals of length
$X^\theta\le H\le X$ for fixed $0<\theta\le1$. They also showed that logarithmically
averaged local Gowers uniformity of every order at lengths
$(\log X)^\epsilon$ for every $\epsilon>0$ suffices for logarithmic
Chowla. Here we fix the block length before letting $X$ tend to infinity.

Let $G$ be a connected, simply connected nilpotent Lie group, $\Gamma$ a
discrete cocompact subgroup and
\[
 G=G_0=G_1\supseteq G_2\supseteq\cdots\supseteq G_{d+1}=\{1\}
\]
a filtration of degree at most $d$, where $d\ge1$.
The groups $G_j$ are closed and connected,
$[G_i,G_j]\subseteq G_{i+j}$, and $G_j=\{1\}$ for $j>d$.
We assume that $\Gamma\cap G_j$ is cocompact in $G_j$ and fix
an adapted Mal'cev basis for $\Gamma$ with rational structure
constants. We use the quotient metric induced by a right-invariant
Riemannian metric on $G$. Write $\mathfrak g_j=\log G_j$ and denote by
$\operatorname{poly}(\Z,G_\bullet)$ the maps $u\colon\Z\to G$ of the form
\[
                \log u(n)=\sum_{j=0}^d n^j X_j,\qquad
                X_j\in\mathfrak g_j .
\]
For $H\in\N$ and $0<\alpha<1$, let
$\mathcal B_H(X,\alpha)$ consist of all blocks $bH+[H]$, $b\in\Z$,
contained in $[X^\alpha,X]$.

\begin{theorem}\label{thm:local}
Let $G/\Gamma$ and $G_\bullet$ be as above. For each Lipschitz
function $F\colon G/\Gamma\to\mathbb C$ and each $0<\alpha<1$, we have
\[
 \lim_{\substack{H\to\infty\\ H=2^j}}\ \limsup_{X\to\infty}
 \frac1{\log X}\sum_{B\in\mathcal B_H(X,\alpha)}
 \sup_{u\in\operatorname{poly}(\Z,G_\bullet)}
 \left|\sum_{n\in B}\frac{\lambda(n)\overline{F(u(n)\Gamma)}}n\right|=0 .
\]
\end{theorem}

The supremum is inside the sum. For example, take
$G/\Gamma=\mathbb R/\Z$, $G_j=\mathbb R$ for $j\le d$, and
$F(x)=e(x)=\exp(2\pi i x)$. On each block one may choose all
coefficients of a real polynomial of degree at most $d$ independently
of the choices on the other blocks.

\subsection{Logarithmic correlations}
We deduce the following consequence for fixed shifts.

\begin{corollary}\label{cor:chowla}
For every integer $k\ge1$ and distinct nonnegative integers
$h_1,\ldots,h_k$,
\[
          \lim_{N\to\infty}\frac1{\log N}
          \sum_{n=1}^N\frac{\lambda(n+h_1)\cdots\lambda(n+h_k)}n=0 .
\]
Equivalently,
\[
          \nu_N\xrightarrow{\,w^*\,}
          \left(\tfrac12\delta_{-1}+\tfrac12\delta_1\right)^{\otimes\Z}.
\]
\end{corollary}

The proposed proof in \cite[Theorem~1.2]{LogConditional} assumes
the generalized Riemann hypothesis for Dirichlet $L$-functions and
treats logarithmic windows $(X/\omega,X]$ with
$(\log X)^c\le\omega\le X$ for fixed $c>0$. The choice $\omega=X$
gives the average in Corollary~\ref{cor:chowla} up to the first term.
Vojdanovski \cite[Theorem~1]{Vojdanovski} states cancellation in the
ordinary mean for pairwise nonproportional affine forms of positive
slope with a periodic weight. Taking all slopes and the weight equal
to one and applying partial summation would give
Corollary~\ref{cor:chowla}. His local estimate
\cite[Theorem~A.1]{Vojdanovski} concerns sliding intervals of any
length $H=H(X)\le X$ tending to infinity. Our proofs do not rely
on the results of either manuscript.

\subsection{Orthogonality of finite order}
For an ergodic measure $\eta$ and $f\in L^\infty(Y,\eta)$ we use
the Host--Kra seminorms
\[
 \Unorm{f}{1}=\left|\int f\,d\eta\right|,\qquad
 \Unorm{f}{k+1}^{2^{k+1}}=
 \lim_{H\to\infty}\frac1H\sum_{h=1}^H
 \Unorm{\overline f\,(f\circ S^h)}{k}^{2^k}.
\]
The characterization of the factors in
\cite[(11) and Lemma~4.3]{HK} gives, for $s\ge0$,
\[
        \E_\eta(f\mid\cZ_s(\eta))=0
        \quad\Longleftrightarrow\quad \Unorm{f}{s+1}=0 .
\]
Write $(\HK{s})$ for the assertion that for every $\nu\in\Flog$
the left-hand side holds for $f=a$ on $\tau_\nu$-almost every
component.

Throughout, $N_i$ denotes a subsequence of prefix lengths tending
to infinity. In $h_{N_i}$ the subscript denotes the length in
the harmonic sum, while $h_j$ in a translate denotes a shift.

\begin{proposition}\label{prop:finite-chowla}
Let $d\ge1$. Suppose that $\nu_{N_i}\to\nu$ weak-$*$ and that
$\E_\eta(a\mid\cZ_d(\eta))=0$ for $\tau_\nu$-almost every $\eta$.
Then for any distinct nonnegative integers $h_1,\ldots,h_{d+2}$,
\[
        \lim_{i\to\infty}\frac1{h_{N_i}}\sum_{n=1}^{N_i}
          \frac1n\prod_{j=1}^{d+2}\lambda(n+h_j)=0 .
\]
In particular, $(\HK{d})$ implies the $(d+2)$-point logarithmic
Chowla conjecture on the full sequence of prefixes.
\end{proposition}

The implication in Proposition~\ref{prop:finite-chowla} follows
from Tao's argument \cite[Remark~3.4]{TaoEquiv} in the subsequence
form stated by Frantzikinakis
\cite[Theorem~1.7 and Proposition~2.7]{FrantzLiouville}.
Indeed, weak convergence gives all logarithmic correlations along
$I=([N_i])_i$. In the notation of \cite{FrantzLiouville},
\[
 \|\lambda\|_{U_{\log}^s(I)}^{2^s}
     =\int \Unorm{a}{s}^{2^s}\,d\tau_\nu(\eta).
\]
The same formula holds for the sequence $f(S^ny_\lambda)$
with $a$ replaced by any cylinder function $f$. For $s=1$ use the
mean ergodic theorem on each component. Apply the induction hypothesis
to $\overline f\,(f\circ S^h)$ for each $h$ and use bounded convergence
in the recursion. With $s=d+1$ the right side vanishes, so the local seminorm
$U^s_{*,\log}(I)$ also vanishes by the cited comparison. This gives
the $(s+1)$-point assertion. In Section~\ref{sec:dynamics} we give
another proof using periodic approximation of correlations.

\subsection{Prime dilations and the exceptional zero}
As in \cite{LogConditional,Vojdanovski}, we use prime dilations to
transfer correlations to longer intervals. The difficulty is to
control the norm of the new test. Indeed, for the weights $1/n$ the
adjoint of $R_pv(n)=-v(pn)$ is $R_p^*v(n)=-p\mathbf1_{p\mid n}v(n/p)$,
so $\|R_p^*v\|^2=p\|v\|^2$.

Vojdanovski \cite[Appendix~A, Parts~I--III]{Vojdanovski} compares
two bands of primes at a common scale. An entropy argument controls
the overlaps between rows of prime multiples. At each step either the correlation transfers or a subtraction
reduces the squared norm of the test. Both approaches keep the
nilmanifold and the observable fixed. In Proposition~\ref{p:extension} we extend polynomial orbits
from prime progressions to the whole interval. One choice of the
extensions gives an averaged error bound simultaneously for all
admissible tests on a second progression.

In \cite[Sections~5--6]{LogConditional}, adjoint averages over prime
divisors lift tests to longer intervals. An orthogonal decomposition
in independent prime variables and a binomial inversion recover
inner product identities at the original length. For a finite list of primes let $E_i$ average
the $i$th variable as in \cite[Proposition~6.1]{LogConditional}.
Since the $E_i$ are commuting orthogonal projections, the products
$P_S=\prod_{i\notin S}E_i$ satisfy
$P_SP_Q=P_{S\cap Q}$.

In our argument this intersection law arises from omitting prime
dilations. Draw $n$ primes independently from one band. For the tests
$x$ of Section~\ref{sec:omission}, form $z_S(x)$ and $z_Q(x)$ from
the same draws by omitting the positions in $S$ and $Q$, respectively.
With $T$ and $U$ the ascent and descent maps of
Section~\ref{sec:transport}, we obtain for $|S|,|Q|\le n/3$
\[
 \E_{\boldsymbol p}\langle z_S(x),z_Q(x)\rangle
 \ \doteq\ \langle (TU)^{n-|S\cap Q|}x,x\rangle,
\]
where $\doteq$ denotes equality up to a controlled error.

To see how to combine the tests, let $B$ be the set of failures
in an auxiliary sequence of $n$ independent Bernoulli trials with
success probability $c$. The indicators $b_S=\mathbf1_{B\subseteq S}$ satisfy
$b_S b_Q=b_{S\cap Q}$, so $\E(b_S b_Q)=c^{n-|S\cap Q|}$.
This is precisely the polynomial evaluated at $TU$ above.
Inclusion--exclusion gives $\mathbf1_{|B|\le n/3}=\sum_S a_S b_S$.
Since the indicator equals its square, the same polynomial
$\Pr(|B|\le n/3)$ governs both the mean and the second moment of
$\sum_S a_S z_S(x)$.

The prime sum estimate in \cite[\S A.20]{Vojdanovski} uses the
Dirichlet case of the extended Riemann hypothesis. We use the
classical zero-free region at bounded heights and a
Vinogradov--Korobov region at large heights. We must cancel a
possible pole while preserving the mean square bound in
Theorem~\ref{thm:propagation}.

Chinis \cite[\S3]{Chinis} and Tao and Ter\"av\"ainen
\cite[\S4]{TTSiegel} used a character on the large primes.
Let $D<Y$ be as in Section~\ref{sec:arith}. If a primitive character
$\xi$ with a real zero $\beta=1-\delta$ meets the conditions there,
we define $h$ completely multiplicatively by
\[
 h(p)=-1\quad(p\le Y),\qquad h(p)=\xi(p)p^{-\delta}\quad(p>Y).
\]
The factor $p^{-\delta}$ places the pole of the Dirichlet series
of $h\xi$ at $\beta$. After removing the Euler factors at $p\le Y$,
the residue calculation is identical for every character of modulus
$q\le D$ induced by $\xi$. A single constant $C$ therefore suffices
for all these twists. For $\eta=\lambda-Ch$ we have
$\eta(pm)+\eta(m)=-C(1+h(p))h(m)$.
The weighted sum of squares in Section~\ref{sec:framework} is
$O(\log(2+\delta\log X)/(1+\delta\log X))$, uniformly up to the
limit $\delta\downarrow0$. If there is no such zero, we use $\lambda$
itself.

Section~\ref{sec:framework} reduces Theorem~\ref{thm:local} to a
comparison of two scales. Sections~\ref{sec:haar}--\ref{sec:transport}
carry out the transfer. We split the final product of primes into two equal parts. On the resulting rectangle, mixed
differentiation of a phase $P(uv)$ gives $(xP'(x))'$ at $x=uv$.
Thus small mixed variation leads to a phase close to a multiple of
$\log x$ in the sense made precise in Section~\ref{sec:rectangle}.
The same splitting gives a mean square estimate in
Section~\ref{sec:arith}. Section~\ref{sec:dynamics} deduces Theorem~\ref{thm:hk} and Corollary~\ref{cor:chowla}.

\section{Block tests and the two scales}\label{sec:framework}

We write $\E_I$ for uniform averaging over a nonempty finite set $I$
and use BCH for the Baker--Campbell--Hausdorff formula.
Fix $0<\alpha<1$ and the filtered nilmanifold and observation $F$ of
Theorem~\ref{thm:local}. By rescaling we may assume that $|F|\le1$.
Implicit constants may depend on these fixed data.
Write
\[
 L=\log X,\quad E_u=\exp(L^u),\quad
 \mathcal I=[X^\alpha,X]\cap\N,\quad
 h_{\mathcal I}=\sum_{n\in\mathcal I}\frac1n\sim(1-\alpha)L .
\]
We use the pairing and norm
\[
 \langle V,W\rangle=\frac1{h_{\mathcal I}}
      \sum_{n\ge1}\frac{V(n)\overline{W(n)}}n,\qquad
 \|V\|^2=\langle V,V\rangle .
\]
The pairing is linear in its first variable and is defined in
particular when one function is bounded and the other has finite
support. Only the normalizing constant depends on $\mathcal I$.
The sum runs over all positive integers, so a change of variables
$n=pm$ introduces no boundary terms.

\subsection{Tests on blocks}
An \emph{atom} is a sequence $n\mapsto F(u(n)\Gamma)$ with
$u\in\operatorname{poly}(\Z,G_\bullet)$. On each block of the
partition of $\N$ into $bH+[H]$, $b\ge0$, we allow a finite sum
\[
            V(n)=\sum_j c_{B,j} F(u_{B,j}(n)\Gamma),\qquad
            \sum_j|c_{B,j}|\le M .
\]
We call $V$ a \emph{block test} with coefficient bound $M$.
The coefficients and polynomials may differ from block to block.
We allow the empty sum and take nonempty sums on only finitely
many blocks.

For $t\ge0$ set $[t]_2=(\log 2)\lfloor t/\log 2\rfloor$. We call
$m$ a grid exponent if $m\in(\log2)\Z_{\ge0}$, so the corresponding
length $H=e^m$ is a power of two. Write $\mathcal W(m,M)$ for the
block tests of length $e^m$ with coefficient bound $M$ vanishing
on all blocks disjoint
from $\mathcal I$. A test may be nonzero on the whole of a block
that meets an endpoint of $\mathcal I$. In particular, a
bound on $\|V\|$ includes its contribution outside $\mathcal I$.

For each prime $p$ one has $\lambda(pm)+\lambda(m)=0$. The next
theorem quantifies how much of this relation is needed to replace
a test on short blocks by one on longer blocks.

\begin{theorem}\label{thm:propagation}
Fix $C_\eta>0$. Let $\eta\colon\N\to\mathbb C$ depend on $X$,
with $|\eta|\le2$ and
\[
 \sum_{p\le X}\frac{1}{p h_{\mathcal I}}
       \sum_{X^{\alpha/3}\le m\le X^3}
       \frac{|\eta(pm)+\eta(m)|^2}{m}\le C_\eta.
\]
Let $k\to\infty$ be a grid exponent with $k\le[L^{0.999}]_2$
and put $M(k)=\exp(k^{0.020})$. There is a constant $c_*>0$
such that for each fixed integer $J_0\ge2$, with
$\theta=c_*4^{-J_0}/8$, every $V\in\mathcal W(k,M(k))$ satisfying
$\|V\|\le1$ admits a block test
\[
 Z\in\mathcal W([\theta L]_2,\exp(3L^{0.020})),\qquad \|Z\|\le1 ,
\]
for which
\[
             |\langle V-Z,\eta\rangle|
             \ll(\log k)^{-1/2}+J_0^{-1/2}.
\]
The implied constant may depend on $C_\eta$ and is independent
of $J_0,k,X,V$. The threshold
for $X$ may depend on $J_0$, and $c_*$ may be taken arbitrarily
small in terms of $\alpha$, the filtered nilmanifold and $F$.
\end{theorem}

\subsection{A covering estimate}\label{sec:covering}
The restrictions of atoms to $[J]$ form a compact set admitting a
$J^{-1}$-net of size $J^{O(1)}$ in the supremum norm.
To see this, for $j=0,\ldots,d$ multiply $u(n)$ successively on the
right by $\gamma^{\binom nj}$ with $\gamma\in\Gamma\cap G_j$ so as
to keep $u(j)$ in a fixed compact set. This preserves the polynomial
condition by BCH. It fixes the preceding values and preserves all
integer cosets. Indeed, for $j>0$ the logarithm modulo $\mathfrak g_j$
has degree less than $j$. Interpolation bounds its value at $j$.
Choose a bounded lift and reduce the remaining factor in $G_j$
by cocompactness. At $j=0$ simply reduce modulo $\Gamma$.
Interpolation now bounds all logarithmic coefficients. On this
compact parameter set BCH bounds displacements on $[J]$ by
$J^{O(1)}$ times the change in the coefficients. A mesh gives the
assertion.

For a positive even integer $q$ and a measure of mass $O(1)$ in
the variable $n$, we obtain
\[
 \left\|\sup_a|\E_{j\in[J]}z(n+j)a(j)|\right\|_1
 \ll J^{A/q}\sup_{|c_j|\le1}\left\|\E_{j\in[J]}z(n+j)c_j\right\|_q
       +J^{-1}\E_{j\in[J]}\|z(n+j)\|_1
\]
by summing $q$th powers over the net. Here $a$ may also range over
products of two atoms with either factor conjugated. We choose $A$
large enough to cover all these families.

\subsection{The terminal estimate}\label{sec:terminal}
The proof of Theorem~\ref{thm:propagation} in
Section~\ref{sec:transport} gives a second conclusion if we keep
the last product of primes in the correlation.
Put $k_*=[L^{.999}]_2$. At scale $k$ partition
$[k^{.9935},k^{.9938})$ from the left into bands $[a,a+k^{.5})$,
discarding the incomplete end. Write $A$ for the primes with
logarithms in such a band, $s_A=\sum_{p\in A}1/p$ and $S=\sum_A s_A$.
At $k_*$, for each band $A$ take
\[
 N=N_A=2\lceil100(d+1)L/(2a)\rceil,\quad r_A=\mathbf1_A/s_A,\quad
 f_A=(\eta\mathbf1_{\mathcal I})*r_A^{*N},
\]
where $*$ denotes Dirichlet convolution.

\begin{proposition}\label{prop:terminal}
Let $k,V$ and $\eta$ satisfy the hypotheses of
Theorem~\ref{thm:propagation}, allowing any fixed uniform bound
on $|\eta|$ in place of $2$. There exist block tests $W_A$ such that
\[
 \langle V,\eta\rangle=S^{-1}\sum_A s_A\langle W_A,f_A\rangle
                 +O((\log k)^{-1/2})+o(1).
\]
Their coefficient bounds are at most $\exp(3L^{.020})$ and their
grid exponents $m_A$ and supports satisfy
\[
 k_*+Na-k_*^{.8}\le m_A\le k_*+Na,\quad
 \log\operatorname{supp}W_A\subset Na+[\alpha L,L]+[-k_*^{.6},k_*^{.6}].
\]
\end{proposition}

Suppose Theorem~\ref{thm:local} fails. Then for some $\epsilon>0$
and a sequence of dyadic $H\to\infty$ the normalized sum exceeds
$\epsilon$ for arbitrarily large $X$ at each $H$. Choose such $X$
with $k=\log H\le k_*$. On each complete block choose a maximizing
atom and rotate its phase so that its pairing with $\lambda$ is
nonnegative. Translation preserves the class of atoms, so the compactness
proved above ensures that the maximum is attained. Set $V=0$ elsewhere.
Then $\|V\|\le1$, the coefficient bound is one and
$|\langle V,\lambda\rangle|\gg1$. It suffices by
Proposition~\ref{prop:terminal} to construct a bounded $\eta$ satisfying
the prime hypothesis and to prove
\[
 \langle V,\lambda-\eta\rangle=o(1),\qquad
 \sup_A|\langle W_A,f_A\rangle|=o(1).
\]
We establish both estimates in Section~\ref{sec:arith}.

\section{Polynomial orbits on progressions and boxes}\label{sec:haar}

We use adapted lattice coordinates and keep the dimension and degree
bounded. The height of a reduced fraction $a/b$ with $b>0$ is
$\max(|a|,b)$. For a matrix we take the maximum over entries, and
for a rational subspace the minimum over basis matrices. At scale $M$, polynomial bounds are
of the form $M^{O(1)}$. By taking minors we obtain such bounds for
sums, intersections, complements and linear sections of rational
spaces of polynomial height. Since brackets lie deeper in the
filtration than either input, BCH is triangular. Hence the maps
between ordered coordinates and logarithms have polynomial height
whenever the structure constants do.

\begin{definition}\label{def:orbit-equivalence}
A filtered polynomial $E$ is \emph{smooth on a real interval $J$}
if $\log E$ is polynomially bounded on $J$. A filtered polynomial
$D$ is \emph{rational} if the ordinary power coefficients of
$\log D$ have a common positive integer denominator of polynomial
size. The numerators may be arbitrarily large. For filtered
polynomials $p,q$ write $p\sim_J q$ if
\[
                  p=E q D
\]
for some $E$ smooth on $J$ and some rational $D$. In a family of
such identities we require uniform bounds. The denominator
may depend on the member of the family.
\end{definition}

On a box of side lengths $T_i$ write $t_i$ for coordinates measured
from an integer corner and $T^\beta=\prod_i T_i^{\beta_i}$. In the
logarithm of a filtered polynomial the coefficient of $t^\beta$
lies in $\mathfrak g_{|\beta|}=\log G_{|\beta|}$. Products and
affine substitutions preserve this property. By interpolation,
smoothness on the box is equivalent to coefficient bounds
$M^{O(1)}T^{-\beta}$. For rational $\rho$ the sequence
$\rho(n)\Gamma$ has a period of polynomial size in each variable.
Indeed every term of the ordered coordinates of
$\rho(n)^{-1}\rho(n+w)$ contains a component of $w$, so it suffices
to clear denominators.

\subsection{Separation of coefficients}\label{sec:separation}
Let $D\ge2$ bound the structure heights and fix a precision exponent
$A$. For each filtered polynomial $g$ we can write
\[
 g=e_0u\gamma,\qquad
 \log u=\sum_{\beta\ne0}t^\beta u_\beta\in
 \mathfrak u=\bigoplus_{\beta\ne0} t^\beta\mathfrak u_\beta,\qquad
 D\le M\le D^{O_A(1)} .
\]
Here $|[t^\beta]\log e_0|\le MT^{-\beta}$, the denominator of
$\gamma$ is at most $M$, and $\mathfrak u$ is a graded Lie
subalgebra of height at most $M$ in the filtered polynomial Lie
algebra. We impose the following coefficient separation condition.
For each form $\ell$ of height $\le M^A$ which is nonzero on
$\mathfrak u_\beta$ and vanishes on $[\mathfrak u,\mathfrak u]_\beta$,
\[
       |\ell(u_\beta)-a/b|>M^A T^{-\beta}
       \qquad (a\in\Z,\ 1\le b\le M^A).
\]

Reduce $g(0)$ in ordered coordinates, putting the bounded part on
the left and the lattice element on the right. Start with the full
algebra of polynomials with zero constant term and $M$ covering
these bounds. If separation fails, choose $v\in\mathfrak u_\beta$
of height $M^{O(A)}$ with $\ell(v)=1$. Replace $u$ by
\[
 \exp(-t^\beta(\ell(u_\beta)-a/b)v)\,u\,\exp(-t^\beta(a/b)v),
\]
absorbing the inverses into $e_0$ and $\gamma$, respectively.
The new coefficient of $t^\beta$ is $u_\beta-\ell(u_\beta)v$.
Intersecting grade $\beta$ with $\ker\ell$ leaves a subalgebra
by the bracket condition. Increase $M$ by a fixed power to cover
the new bounds. The dimension drops at every step, giving the
asserted bound on $M$. Set $\mathfrak h=\sum_\beta\mathfrak u_\beta$
and give $H=\exp\mathfrak h$ the induced filtration.

\begin{lemma}[Haar replacement]\label{l:haar}
Fix $B\ge1$ and take $A$ and then $C(B)$ sufficiently large.
Suppose $T_i\ge M^{C(B)}$. In the mean over the integer box of
\[
             F(e_0(t)u(t)h(t)\rho(n)\Gamma)
\]
one may replace $u(t)h(t)$ by integration against Haar probability
on $H/\Lambda$ with error $O(M^{-B})$, using the lattice below.
Here $n=t$, the filtered polynomials $h$ in $H$ and $\rho$ in $G$
have denominators $\le M^B$, and
$|F(x)|\le M^B$, $|F(\exp(v)x)-F(x)|\le M^B|v|$.

In one variable one may instead average over $N$ consecutive integers
$n$ with weight $L'\mathbf1_{L'\mid n}$, $L'\mid L$, taking
$t=(n-a_L)/L$, $a_L$ the first multiple of $L$ in the interval,
and $T=N/L$. Assume also that $\rho(n)\Gamma$ has a period
$\le M^B$ prime to $L$. The means for all $L'\mid L$ then agree
up to $O(M^{-B})$.
\end{lemma}
\begin{proof}
The polynomial bounds may depend on $B$. Scale a rational layer
basis of $\mathfrak h$ by an integer of polynomial size clearing
denominators in BCH and both coordinate conversions. A term of degree
$j$ gains the $(j-1)$st power of the scale. Clear also the denominators
for inclusion followed by $\operatorname{Ad}(\rho(n)^{-1})$ and
ambient ordered conversion. These maps are polynomial in $n$ and
the input coordinates and vanish at zero input. Thus integer
logarithms coincide with integer ordered coordinates. The tails of
the basis span ideals, so successive right reduction gives a lattice
$\Lambda$. Since $\rho(n)^{-1}\Lambda\rho(n)\subseteq\Gamma$
for all integer $n$, the integrand descends to $H/\Lambda$.

Divide each side into $K=\lceil M^b\rceil$ equal parts and separate
the residues of $n$ modulo a period $q$ of polynomial size, prime
to $L$ in the weighted case. Freezing $e_0$ on each piece costs
$O(M^{O(1)}/K)$ by BCH and the derivative bounds, allowing for
an endpoint shift of at most one. The resulting test on $H/\Lambda$
has polynomial Lipschitz norm in the metric of
\cite[Definitions~1.2(iii) and~2.2]{GT}. Indeed the basis inclusion
and $\operatorname{Ad}(e_0)$ have polynomial size, so we can telescope
along ordered exponentials and then along chains. After Haar
replacement each residue has weighted density $1/q$ up to rounding,
since $(q,L')=1$. Counting on the pieces gives agreement across
$L'$ to $O(M^{O(1)}K/T)$ plus the freezing error.

For trivial $H$ the replacement is exact. Otherwise parametrize each piece and residue by $x_i\in[J_i]$.
We claim that $k(x)=(uh)(t(x))$ is $\delta$-equidistributed
for $\delta=M^{-b'}$. Otherwise we obtain a nonzero horizontal
form $\ell$ on $\mathfrak h$, vanishing on brackets, of polynomial
height such that
\[
      \ell(\log k(x))=S(x)+Q(x),\qquad
      |[x^\beta]S|\le M^{O(1)}J^{-\beta},
\]
where $Q$ has polynomial denominator. In one variable this follows
from \cite[Theorem~2.9]{GT} by clearing factorials and rounding
the constant term. Take $b'$ large enough that the adapted basis
is $\delta^{-1}$-rational. The polynomial difference criterion
holds by BCH since each difference gains one filtration level
relative to degree.

For unequal sides we derive the assertion from lines. The short
side obstruction to \cite[Theorem~8.6]{GT} is discussed in the
2015 revision of \cite{GTerr}. Put
$m=\lfloor\sqrt{\min J_i}\rfloor$, $D_i=\lfloor\delta^2 J_i/m\rfloor$.
For independent uniform $a_i\in[J_i-mD_i]$, the law of $a+ls$
differs from uniform on the box by $O(\delta^2)$ in total variation
for each $s_i\in[D_i]$, $l\in[m]$. Rotate one witnessing test
to have positive real discrepancy. Averaging over $a,s,l$ gives
a fixed $a$ with real discrepancy $\ge\delta/2$ along a proportion
$\gg\delta$ of the directions. There are only polynomially many
possible forms from the line theorem, so one $\ell$ works on a
proportion $\ge M^{-O(1)}$. Writing
$\ell(\log k(a+x))=\sum c_\beta x^\beta$, we get there, for each
$j>0$ and a fixed factorial $q_0$,
\[
 \left\|q_0\sum_{|\beta|=j} c_\beta s^\beta\right\|_{\mathbb R/\Z}
 \le M^{O(1)}m^{-j}.
\]
If a polynomial is within $\epsilon$ of integers on a proportion
$\sigma\ge M^{-O(1)}$ of the directions, each coefficient is within
$M^{O(1)}\epsilon D^{-\beta}$ of a rational of polynomial denominator,
provided $\epsilon$ is sufficiently small and the sides sufficiently
long in powers of $M$. Indeed at least half the good points lie on
first-coordinate fibres of density $\ge\sigma/2$. Take
$2\epsilon\le\sigma/8$ and apply \cite[Lemma~4.5]{GT} on these
fibres, recovering the constant term from one good value.
By pigeonholing, one multiplier works on a proportion $\ge M^{-O(1)}$
of the fibres. Apply induction to each resulting coefficient polynomial.
Since $mD_i\asymp\delta^2J_i$, translating back gives the asserted
decomposition $S+Q$.

In each coordinate the inverse substitution is
\[
                 x=(rt-c)/q,\qquad c\in\Z,\quad
                 |c|\ll rT,\quad qJ\gg rT/K .
\]
On boxes $r=1$. In the weighted case write $n=n_0+qL'x$,
so $r=L/L'$ and $c=(n_0-a_L)/L'$ are integers. Hence $r$ introduces
no denominator, and $r/(qJ)\ll K/T$ gives bounds
$M^{O(1)}T^{-\beta}$ for the smooth coefficients. Subtract
$\ell(\log h)$, which has polynomial denominator, and extend $\ell$
by minors. It is nonzero on some $\mathfrak u_\beta$, contradicting
coefficient separation for $u$. Choose $b,b'$ to cover the test
and error bounds, then $A$ to cover all resulting powers and
finally the length exponent.
\end{proof}

\section{Extending orbits from prime progressions}\label{sec:extensions}

Write $b_q(n)=q\mathbf1_{q\mid n}$, including $b_1=1$.
A row consists of a prime $p_i$ and an atom $f_i(m)=F(g_i(m)\Gamma)$.
An extension is an atom
\[
 x_i(n)=F(g_i(n/p_i)\Lambda_i(n/p_i)\Gamma),\qquad x_i(p_i m)=f_i(m),
\]
where the filtered polynomial $\Lambda_i$ takes lattice values
at integers. We evaluate polynomials at real arguments via logarithms.

\begin{proposition}\label{p:extension}
Let $D=\exp(k^{.4})$, $P=\exp(k^{.9})$ for large $k$.
On an interval $I$ of $N\ge Y_*^{C_*}$ consecutive integers take
a finite list of rows with
\[
 P\le p_i\le Y_*,\qquad \sum_i|c_i|\le W,\qquad
 \sum_{i:p_i=p}|c_i|\le WD/p,\qquad 1\le W\le\exp(O(k^{.16})).
\]
For sufficiently large $C_*$ there exist extensions such that,
simultaneously for every atom $f$ and every $q$ equal to $1$ or
a prime in $[P,Y_*]$,
\[
 \sum_{i:p_i\ne q}|c_i|\left|\E_{n\in I}
 b_q(n)(b_{p_i}(n)-1)x_i(n)\overline{f(n/q)}\right|\ll D^{-1}.
\]
\end{proposition}

Call $(q,f)$ a partner. On the progression $n=qm$ its values
$f(m)$ are already prescribed. We must choose each $x_i$ once
for all partners. The exceptional rows may depend on the partner.

\begin{proof}
\emph{The congruences for one partner.}
Fix a representative $f(m)=F(g(m)\Gamma)$ for each partner.
For each row with $p=p_i\ne q$ let $L=pq$, let $a_L$ be its
first multiple in $I$ and put $I_q=\{m\in\Z:qm\in I\}$. Fix a
factorization as in Section~\ref{sec:separation} in $G^2$,
\[
 (g_i(n/p),g(n/q))=e(t)u(t)\gamma(t),\qquad
 t=(n-a_L)/L,\qquad T=|I_q|/p .
\]
Write $H$ for the group of $u$, $R=\Z_{(p)}$, and $\mathcal P(K;t)$
for filtered polynomials in $K$ with logarithmic coefficients in
$R$, that is, with denominators prime to $p$. We seek a correction
$\Lambda\in\mathcal P(G;n/p)$ satisfying
\[
 \gamma(t)(\Lambda(n/p),1)\in\mathcal P(H;t)\mathcal P(G^2;pt).
\]
Equal primes impose no condition. Since $n/p=a_L/p+qt$ and $P$
exceeds every fixed power of $M\le D^{O_A(1)}$, the left side is
integral at $p$ in $t$. The first factor on the right can be
absorbed in Haar measure. The second must be integral at $p$
in $pt=m-a_L/q$.

Write the left side uniquely as $\exp Z\exp U$ along $\mathfrak h$
and a rational complement of height $M^{O(1)}$ obtained by extending
bases along the layers. In each layer subtract the BCH terms from
earlier layers and split linearly. The resulting coordinates are
filtered and depend polynomially on the input with bounded degree
and height $M^{O(1)}$. The coordinate $U$ is unchanged by left
multiplication by $H$. Since the coordinate maps are integral
at $p$, the factorization condition implies
$[t^l]U\in p^l R^{\dim G^2}$ for $1\le l\le d$. Conversely
these divisibilities make $\exp U$ an admissible second factor.

For corrections with integer logarithmic coefficients, $Z,U$ have
denominator $M^{O(1)}$ in $t$. The divisibilities give the same
bound for $\rho(m)=\exp U((m-a_L/q)/p)$ in $m$, hence a period
of polynomial size prime to $p$ modulo $\Gamma^2$. On $n=qm$,
$b_p(n)=b_p(m)$ and $a_L/q$ is the first multiple of $p$ in $I_q$.
Apply Lemma~\ref{l:haar} with $h=\exp Z$, $\rho(m)$ and
$F\otimes\overline F$ to compare the means on $I_q$ with and
without $b_p(m)$. The error is $O(D^{-6})$, also after multiplication
by $q|I_q|/N\ll1$. Choose $B\ge6$ covering the powers of $M$
above before fixing $A$, then increase $C_*$.

\emph{Reduction to finitely many partners.}
Divide each congruence by $p^l$. It requires that a row in
$p^{-d}R^b$ pair integrally over $R$ with the vector of all monomials
through a fixed degree in the coefficients of $\log\Lambda$, including
$1$. The length $b$ is fixed. Adjoin these rows to $R^b$.
The resulting module determines the conditions on actual coefficient
vectors. A partner excluding a current solution strictly enlarges
the module. Since $|p^{-d}R^b/R^b|=p^{bd}$, at most $r=bd$ such
increases are possible. Thus for each row we recover the module
of any finite collection by adjoining to $R^b$ the conditions
of at most $r$ partners.

\emph{Compatibility.}
Fix at most $r$ partners. We claim that outside $D^{O(1)}$ primes
each row admits a simultaneous solution. Exclude the partner primes
and choose one offending row per remaining exceptional prime.
Group these rows by their tuple of pair groups $H$ and by the cells
of side $D^{-b_0}$ containing the vectors $\log e(0)$.
Height and smoothness give $D^{O(1)}$ classes for fixed $b_0$.

Suppose distinct $p,p'$ share a class. Let $Q$ be the least common
multiple of the partner moduli. Set $J=pp'Q$, $n=a_J+Jz$, $S=N/J$,
where $a_J$ is the first multiple of $J$ in $I$. Concatenate all
pairs for $p$ followed by all pairs for $p'$, retaining the notation
$e,u,\gamma$. Each $t=\tau+\sigma z$ has integral slope
$\sigma=J/L\asymp T/S$ and integral shift
$\tau=(a_J-a_L)/L\in[0,\sigma)$. Then $eu\gamma$ lies in the
subgroup $A_1$ identifying the row coordinates within each half and
corresponding partner coordinates across halves. Also $u$ lies in
the product $B_1$ of the pair groups. Both subgroups are invariant
under interchange of the halves.

We claim that
\[
 \gamma=(h_1,h_2)(c,c)(a_1,a_2),\qquad
 (h_1,h_2)\in B_1,\quad (a_1,a_2)\in A_1
\]
with $c$ constant and filtered polynomial factors of denominator
$D^{O(1)}$. Indeed $e=(eu\gamma)\gamma^{-1}u^{-1}$ puts $e$ and
$\gamma^{-1}$ in the same double coset under these filtered
polynomial actions. In degree $l$ the coefficients of $\log e$
are $O(D^{O(1)}S^{-l})$. Its constant term is symmetric up to
$O(D^{-b_0}+D^{O(1)}/S)$ by the shifts. The coefficients of
$\log\gamma^{-1}$ have denominator $D^{O(1)}$.

Write $\mathfrak k_j$ for the $j$th layer of the Lie algebra of
the ambient product group. Let $F_j$ consist of the polynomials
whose degree $l$ coefficient lies in $\mathfrak k_{\max(j,l)}$. Normalize both logarithms successively
to the same symmetric constant $C$ of height $D^{O(1)}$, initially
zero modulo $F_1$. Given agreement modulo $F_j$, a change
$x\mapsto\exp X\,x\exp(-Y)$ preserves it precisely when
\[
 X-\operatorname{Ad}(\exp C)Y\in F_j,\qquad
 X\in\log A_1,\quad Y\in\log B_1
\]
for filtered polynomials $X,Y$. Indeed, the relative change is
$\exp X\exp(-\operatorname{Ad}(x)Y)$.
Modulo $F_{j+1}$ we may replace $x$ in the adjoint action by
$\exp C$ since $F_j$ is central there. The increment in
$F_j/F_{j+1}$ is thus the displayed difference modulo $F_{j+1}$.

These increments form a linear space containing the difference
between the two layers by the common double coset. Use the same
projection onto this space for both representatives, and the same
linear right inverse to lift the negative projections to $X,Y$.
Since $C$ is constant and symmetric, we may choose rational
splittings by degree and by eigenspace of the interchange, of
height $D^{O(1)}$ by minors. The two layers now agree.
On the rational side BCH preserves the denominator bounds, including
those for the multipliers. On the smooth side it preserves the
degree bounds. Equivariance and polynomial derivative bounds amplify
the symmetry error by at most $D^{O(1)}$. Thus each positive degree
coefficient and the antisymmetric constant part have magnitude
$\ll D^{O(1)}(D^{-b_0}+S^{-1})$ and denominator $\le D^{O(1)}$.
The powers here are independent of $b_0,C_*$. Choose these successively
large using $S\ge Y_*^{C_*-r-2}$. Rational spacing forces all these
terms to vanish. The common constant still has height $D^{O(1)}$.
Induction and inversion give the claimed factorization.

Writing $\gamma=(\gamma_1,\gamma_2)$ gives
$\gamma_1(a_1^{-1}a_2)=h_1h_2^{-1}\gamma_2$.
The correction $a_1^{-1}a_2$ is trivial on partners and identical
on row coordinates, integral at $p$ in $n/p$ since $J/p$ is a unit.
The factor $h_1h_2^{-1}$ is integral at $p$ in $z$ in the pair
groups. Also $\gamma_2$ is integral in $pz$ since each second-half
slope is divisible by $p$. Every first-half slope is a unit, so
substituting $z=(t-\tau)/\sigma$ and $pz=(pt-p\tau)/\sigma$
solves the factorization conditions simultaneously, a contradiction.

\emph{Selection.}
Give row $i$ mass $|c_i|/W$ and start with identity corrections.
Whenever a partner excludes current solutions on active mass
$>\delta=D^{-6}$, adjoin it. Discard rows at exceptional primes
for every subset of at most $r$ selected partners. On each remaining
row the module bound gives a solution for all selected partners.
Choose such a solution. Score the row by $\log_p|\mathcal L/R^b|$
for its module $\mathcal L$, and discarded rows by $r+1$.
The weighted sum of scores increases by $>\delta$ since each
excluded correction forces a strict increase or removal of its row.
The sum is at most $r+1$. Thus at most $(r+1)/\delta$ partners
are selected. Only $D^{O(1)}$ subsets arise, costing discarded
mass $D^{O(1)}/P<\delta$ by the per-prime bound.

Replace each unknown modulo $p^d$ by a multiple of a fixed integer
clearing denominators in the conversion from layer bases to ordered
lattice coordinates. This is possible since $p$ is large. The
conversion maps vanish at zero, so we obtain lattice values. All satisfied
congruences persist. Use the identity on discarded rows. For each
partner the failing rows have mass at most $2\delta$. On these rows
counting multiples of $q$ and $pq$ bounds the expectation by $O(1)$.
The total is $O(W\delta)\ll D^{-1}$.
\end{proof}

\section{Transport by omitting primes}\label{sec:transport}

An ascent extends a test to longer blocks. A descent averages its
values at prime multiples. We combine returns of different lengths
by inclusion--exclusion on the positions omitted from a common
sequence of primes.

\subsection{Scales and sampling}
At scale $k$ use the narrow bands of Section~\ref{sec:terminal}.
For $k<k_*$ put $K=\min([k^{1.0001}]_2,k_*)$. Take large bands
$B_i$ with logarithmic endpoints $b_i,2b_i$, where
$b_i=4^{i+1}K$, $0\le i<J$, and $J$ is maximal subject to
$b_{\max}=2b_{J-1}\le k^{1.0004}$. At $k_*$ use either the terminal
estimate with its prescribed $N$, or one more ordinary step for
Theorem~\ref{thm:propagation} with $K=[\theta L]_2$, $J=J_0$ and
$b_{\max}\le c_*L/4$.

Denote the endpoints of either kind of band by $a_A,b_A$. Write
$a=a_A$ for a narrow band. Mertens' estimate gives
$s_A=\log(b_A/a_A)+O(1/a_A)\gg1/k$, $S\asymp\log k$ and
$s_{B_i}\asymp1$. Except in the extra step, $J\asymp\log k$.
Fix $C_3\ge\max(20,C_*)$ with $C_*$ as in Proposition~\ref{p:extension},
and an even $q_0>2(A_0+2)$, where $A_0$ is the exponent $A$
in the covering estimate of Section~\ref{sec:covering}.
In ordinary steps take
\[
 N=2\lceil 100C_3 b_{\max}/(2a)\rceil,\qquad
 q_0(40Nb_A+6b_{\max})\le\alpha L/24 .
\]
The inequality follows from $k\le L^{.999}$ and the bound on
$b_{\max}$, choosing $c_*$ small enough in the extra step.
Always $N\le k^{.008}$ since $L\ll k_*^{1/.999}$.
Write $\doteq$ for an error $O(e^{-c k^{.4}})$ in absolute value
or norm, allowing boundedly many decreases of $c>0$.

Draw primes independently with probabilities
$w_{A,p}=\mathbf1_A(p)/(ps_A)$. Put
\[
 R_pu(n)=-u(pn),\quad D_pu(n)=-b_p(n)u(n/p),\quad
 (\widetilde U_A,D_A,M_A)=\E_{p\sim A}(R_p,D_p,b_p).
\]
Then $R_p^*=D_p$, $R_pD_p=pI$ and $R_pD_q=D_qR_p$ for $p\ne q$.
For $t\le 2k^{.008}$ draws from bands $A_j$, put $P=\prod_{j=1}^t p_j$
and $M_{[t]}(n)=\E P\mathbf1_{P\mid n}$. On supports of logarithmic
width $O_d(L)$ we have the moment bound
\[
 \E\|R_{p_1}\cdots R_{p_t}u\|^2=\langle M_{[t]}u,u\rangle
       \le e^{O(t\log k)}\|u\|_\infty\|u\|.
\]
Indeed, substitution gives the equality, including repeated primes.
In the $q$th moment of $M_{[t]}$ group the $qt$ positions by equality
in at most $(qt)^{qt}$ ways. Since $pw_{A,p}\ll k$ and multiples
of $l$ have harmonic mass $O_d(1/l)$, each distinct prime costs
a reciprocal sum $O(\log k)$. This gives $e^{O_q(t\log k)}$ for
fixed $q$. Apply Cauchy--Schwarz with $q=2$.

Allow tests with coefficient bound $e^{O(k^{.15})}$ at height
$\nu\ge-o(L)$ on grids $k^{.8}\le m\le\nu+\alpha L/12$ supported in
$\mathcal J_\nu=e^\nu[X^{\alpha/3},X^3]$. For two such tests and
$q_0\sum_j b_{A_j}\le\alpha L/8$ we claim the sampling estimate
\[
 \langle Mu,v\rangle\doteq\mu\langle u,v\rangle,\quad
 (M,\mu)=(M_{[t]},1)\quad\text{or}\quad
 ((M_A-1)(M_{A'}-1),\sum_p(p-1)w_{A,p}w_{A',p}),
\]
using the two indicated bands in the second case.

Independent prime valuations with tails $p^{-l}$ at level $l$
give these means and moment bounds. Put $W=\lfloor e^{k^{.7}}\rfloor$.
On $e^\nu[X^{\alpha/3}/2,2X^3]$ the harmonic sum of a product of
$q_0$ translates of $M-\mu$ by shifts in $[W]$ equals the mass
times its expectation with independent copies at distinct shifts,
up to $O(e^{-k^{.9}/2})$. Indeed, a prime $p>W$ cannot divide two
distinct translates. Such coincidences in the model cost at most
$e^{O(t\log k)}\sum_{p\ge\exp(k^{.9})}p^{-2}$. Otherwise take the
maximum required valuation at each prime. The Chinese remainder
theorem and partial summation give error $O(X^{-\alpha/4})$ per
congruence with total absolute coefficient sum at most
$\exp(q_0\sum b_{A_j}+O(t\log k))$.

A shift occurring once gives zero expectation, leaving
$O_{q_0}(W^{q_0/2})$ tuples. Thus the $q_0$th moment of a window
average with fixed weights of modulus at most one is
$\ll W^{-q_0/2}e^{O(t\log k)}+e^{-k^{.9}/2}$. Since $A_0/q_0<1/2$,
the covering estimate gives $O(e^{-c k^{.7}})$ in $L^1$ even
maximizing over products of atoms. Translate the whole pairing
and average. Inside blocks expand both tests in atoms of the shift.
Boundary windows have mass $O(We^{-k^{.8}})$, negligible by second
moments. Weight variation costs $O(WX^{-\alpha/4})$ times moment
and coefficient bounds. This proves the claim.

\subsection{A decomposition of the adjoint}
From exponent $m$ descend to $[m-b_A-k^{.6}]_2$ or ascend to
$[m+a_A-k^{.6}]_2$, allowing finer outputs and keeping grids
$\ge C_3 b_A$. On each output block retain a term of $\widetilde U_Au$
or $D_Au$ if its multiples or integral quotients, respectively,
form a nonempty subset of one source block. Use empty sums on zero
blocks. These restrictions give $U_Au\doteq\widetilde U_Au$ and
$D'_Au\doteq D_Au$. Indeed, per prime each source block loses at
most two partial blocks on descent. On ascent lost source points
lie within one plus the output length divided by $p$ of an endpoint.
Both fractions are $O(e^{-k^{.6}})$ also in harmonic mass.
Substitution cancels $p$ on ascent, so the $L^1$ errors are
$\ll e^{O(k^{.15})-k^{.6}}$. The $L^4$ errors are $\le e^{O(k^{.15})}$
by the fourth moment bound for $M_A$ on ascent and the supremum
bound on descent. Interpolate with exponents $1/3,2/3$.

On each upward block of exponent $m'$ replace every retained
$-w_{A,p}c\,b_p(n)x(n/p)$ by $-w_{A,p}c\,x'(n)$ using
Proposition~\ref{p:extension} with $Y_*=\exp(m'/C_3)$.
Call the result $T_Au$. One source block per prime and $pw_{A,p}\ll k$
allow $W=\exp(k^{.16})$. Both $U_A,T_A$ preserve coefficient bounds.
The error $E_Au=D_Au-T_Au$ satisfies
\[
 \langle E_Au,v\rangle\doteq0,\qquad
 \langle E_Au,D_Bw\rangle\doteq
        \sum_p p w_{A,p} w_{B,p}\langle u,w\rangle .
\]
Initially take $v$ at least as coarse as the output. For the second
pairing use a common admissible grid $m'\ge C_3\max(b_A,b_B)$.
Apply the proposition with partner $1$ for the first pairing and
each prime $q$ of $D'_B$ for the second. Only $p=q$ remains.
Terms with one divisibility condition cost
$e^{O(k^{.15})}\sum_p w_{A,p}w_{B,p}$ by counting, negligible since
$\max_p w_{A,p}\ll k e^{-k^{.9}}$. For two use $D_p^*D_p=pI$,
restoring the lost fractions weighted by $\sum_p p w_{A,p}w_{B,p}\ll k$.
The moment bounds absorb relative weight variation $O(X^{-\alpha/4})$.
Restore the unrestricted adjoints by the preceding norm estimates.

On a common output grid the first estimate gives
$\langle E_Au,T_Bw\rangle\doteq0$, so the second also holds with
$E_Bw$ in place of $D_Bw$. For $B=A$, commuting $R_p,D_q$ gives
\[
 \langle D_Au,D_Aw\rangle-\langle\widetilde U_Au,\widetilde U_Aw\rangle
 =\sum_p w_{A,p}^2(p\langle u,w\rangle-\langle R_pu,R_pw\rangle).
\]
The terms with $R_p$ are negligible by the moment bound and
$\max_p w_{A,p}$. The other terms cancel the error pairing, giving
$\langle T_Au,T_Aw\rangle\doteq\langle\widetilde U_Au,\widetilde U_Aw\rangle$.

For two choices $T,T'$ in band $A$, take $Tu$ on the coarser grid.
The diagonal identity on each grid gives $\|T'u\|^2\doteq\|Tu\|^2$.
Moreover $\langle T'u,Tu\rangle\doteq\langle D_Au,Tu\rangle
\doteq\|Tu\|^2$, whence $\|T'u-Tu\|\doteq0$. Thus for a finer test
$v$ we may reselect the extension on its grid provided the exponent
is at least $C_3 b_A$. Cauchy--Schwarz absorbs the change since
$\|v\|\le e^{O(k^{.15})}$. For two bands use the finer output grid
when its exponent is at least $C_3\max(b_A,b_B)$. In particular
$\langle U_Au,v\rangle\doteq\langle u,D_Av\rangle
\doteq\langle u,T_Av\rangle$ whenever the grids for $u,T_Av$ have
exponents at least $C_3 b_A$. This comparison is local to the pairing.

For separate choices $T_i$ in one band and
$\sum_i|\lambda_i|\le e^{O(k^{.15})}$, the Gram identity on the
finest output grid gives
\[
 \left\|\sum_i\lambda_i T_i u_i\right\|^2
 \doteq\left\|\widetilde U_A\sum_i\lambda_i u_i\right\|^2
 \le\left\|\sum_i\lambda_i u_i\right\|^2+O(e^{-c k^{.4}})
\]
by Jensen and sampling one prime. The same holds for cuts $U_A$.
Thus a linear relation with residual norm $d_0$ has residual norm
at most $d_0+O(e^{-c k^{.4}/2})$ after one operation, by
$\sqrt{d_0^2+\epsilon}\le d_0+\sqrt\epsilon$. This also covers
replacing a sum by its separate terms before applying a map.

Suppress subscripts in a narrow band. Testing against $v=UTu-TUu$ gives
\[
 \langle UTu,v\rangle\doteq\langle Tu,Tv\rangle
 \doteq\langle Uu,Uv\rangle\doteq\langle TUu,v\rangle.
\]
Hence $\|v\|\doteq0$. Moving one descent at a time just before the
first remaining ascent in application order gives
$U^jT^{j+l}\doteq T^l C^j$ with $C=TU$. Each adjacent interchange
costs the local error plus the additive errors of the outer maps.
There are $O((j+l)^2)$ interchanges and the path dips at most one
descent below the starting grid. Keep auxiliary grids above $2C_3b_A$.

To restore unrestricted descents, telescope from the outside in.
Each term has one error $e=(\widetilde U_A-U_A)w$ on a cut input,
with $\|e\|\doteq0$ and $\|e\|_\infty\le e^{O(k^{.15})}$.
Apply the moment bound once to the whole outer product $\mathcal R$
of $t$ independent dilations, possibly from different bands,
\[
 \E\|\mathcal R e\|^2\le e^{O(t\log k)}\|e\|_\infty\|e\|\doteq0.
\]
Jensen allows any of these outer variables to be averaged.
Since $t\le 2k^{.008}$, polynomially many steps and coefficient sums
$e^{O(N)}$ preserve $\doteq$.

\subsection{The return and its cost}
Start with $f$ on grid $k$ in $[X^\alpha/2,2X]$, with $\|f\|\le1$
and coefficient bound $\exp(3k^{.020})$. In ordinary steps set
$\nu=0$. Each composition below, including auxiliary tests, uses at
most $40N$ narrow and six large operations. Logarithmic supports
shift within $[a_A-1,b_A+1]$ on ascent and its negative on descent,
as completing blocks costs less than one. Our bound on
$40Nb_A+6b_{\max}$ ensures the support and upper grid restrictions.
At the terminal step take $\nu$ equal to $a$ times the number of
ascents minus $a$ times the number of descents. Then
$-2a\le\nu\le(N+2)a$, the grid exponent is at most $k+\nu$ and
logarithmic supports lie within $O(k^{.51})$ of $\nu+[\alpha L,L]$
since $N(k^{.5}+1)\ll k^{.51}$. This justifies the relative block
lengths inductively. For lower bounds count $\pm a$ per narrow
operation, use the adverse endpoints for large bands and allow
$\Delta=k^{.8}$ total loss for narrow widths, margins and rounding.
Recompute reordered compositions from their inputs. Sums use the finest grid.

Fix a narrow band. Let $B$ be the failure set in $n=3N/2$
independent trials of success probability $c$. Put $m=N/2$ and
\[
 \Phi(c)=\Pr(|B|\le m)=c^N R(c),\qquad H(c)=(1-\Phi(c))/(1-c).
\]
Each outcome counted by $\Phi$ requires at least $N$ successes.
If $l$ counts failures in $n-1$ trials, the binomial formula gives
$H(c)=\E(n\mathbf1_{l\ge m}/(l+1))\le3$, extending by continuity at one.

Write $[P]_x=\langle P(C)x,x\rangle$, evaluating termwise.
For the expected payoff $P(c)$ of a function taking values in $[0,b]$
on at most $3N$ trials, $\Re[P]_x$ lies between $0$ and $b\|x\|^2$
up to negligible error. Indeed, the adjoint pairing makes $C$
self-adjoint to this precision. In each outcome $c^i(1-c)^j$
move half the powers across, leaving $I,C,I-C$ or $C-C^2$.
All are positive to this accuracy by contraction, the last giving
$\|Uy\|^2-\|TUy\|^2$. Apply the same argument to the complementary
payoff. Squares use independent copies. The binomial theorem bounds
absolute coefficient sums by $e^{O(N)}$ for bounded payoffs.
All auxiliary grids stay above $k-2a-\Delta>2C_3b_A$.
Thus
\[
 g_A=H(C)f,\quad y_A=\Phi(C)f\doteq\widetilde U_A^N T^N R(C)f,
 \qquad \|g_A\|\le3+o(1),\quad \|y_A\|\le1+o(1).
\]

Put $v=Ug_A$. Then $f-y_A\doteq g_A-Tv$.
Both $\langle\widetilde U_Ag_A-M_Ag_A,\eta\rangle$ and
$\langle D_Av-v,\eta\rangle$ equal
\[
 -\sum_p w_{A,p}\sum_s
       \frac{u_p(s)\overline{\eta(ps)+\eta(s)}}{s h_{\mathcal I}},
 \qquad u_p(s)=g_A(ps),\ v(s)\quad\text{respectively}.
\]
Here $s\in\mathcal J_0$ on the supports. Average with weights $s_A/S$.
Since $\E_{p\sim A}\|u_p\|^2\ll1$ by sampling and contraction,
Cauchy--Schwarz and the prime hypothesis give $O(S^{-1/2})$.
Adding the two identities leaves $E_Av-(M_A-1)g_A$ in place
of $f-y_A$ up to these errors. In each family distinct bands give
negligible pairings and the squared norms are $\ll1/s_A$ by the
error pairing and the sampling estimate, respectively. Thus both
weighted averages have norm $O(S^{-1/2})$, proving
\[
 \langle f,\eta\rangle=S^{-1}\sum_A s_A\langle y_A,\eta\rangle
                         +O(S^{-1/2}).
\]

\subsection{A coarser approximation}
In an ordinary step let $V\in\mathcal W(k,M)$ with $\|V\|\le1$ and
$M=\exp(k^{.020})$ (allow $\exp(2k^{.020})$ in the extra step).
Project onto $\mathcal W(K,D)$, a compact convex set by compactness
of the atoms and finite-dimensional convexity with phases and zero
allowed. Comparing the projection with its radial contractions
bounds its norm by one. Among $M\exp(jk^{.012})$,
$0\le j\le\lceil k^{.004}\rceil$, choose consecutive $D,D'$ such that
the squared distance drops by at most $k^{-.004}$.
For the projection $Z$ at $D$, $f=V-Z$ meets the above requirements and
\[
 |\langle f,G\rangle|\ll k^{-.002}\quad
 (\|G\|\le2,\ \text{grid}\ge K,\ \text{coefficient bound}\le D e^{k^{.012}/2}).
\]
Indeed, restrict $G$ to $K$-blocks meeting $\mathcal I$ and rotate its
phase. Comparing with $Z+k^{-.002}G$ at $D'$ gives
$2k^{-.002}|\langle f,G\rangle|\le k^{-.004}(1+\|G\|^2)$.

Let $\mathcal L=J^{-1}\sum_i\widetilde U_{B_i}$. Then
$\langle y_A,\eta\rangle=\langle\mathcal L y_A,\eta\rangle+O(J^{-1/2})$.
Apply the first sign identity to $y_A$ with weights $w_p\ll1/(Jp)$,
sampling one prime without a grid descent. By counting congruences
the squared norm of $\sum_p w_p(b_p-1)$ on $\mathcal J_0$ is
$\ll\sum_p p w_p^2+e^{2b_{\max}}X^{-\alpha/3}\ll1/J$.
Now apply Cauchy--Schwarz with $y_A$.

\subsection{The omission identity}\label{sec:omission}
We work in an ordinary step. Fix the extensions before drawing
$n$ independent primes in $A$ on a probability space $\Omega$.
Use the same draws for all subsets. Let $R_I$ be the product of
$R_p$ at positions in $I$. For $S\subset[n]$ of size $\le m$ put
\[
 z_S(x)=R_{[n]\setminus S} T^{n-|S|}x,\qquad b_S=\mathbf1_{B\subseteq S}.
\]
For random tests write $\langle u,v\rangle_\Omega=\E_{\boldsymbol p}
\langle u,v\rangle$ and $\|u\|_\Omega^2=\langle u,u\rangle_\Omega$.
For $x=f$ or the coarser test below we claim
\[
 \E_{\boldsymbol p} z_S(x)\doteq (\E b_S)(C)x,\qquad
 \langle z_S(x),z_Q(x)\rangle_\Omega\doteq[\E b_S b_Q]_x
                 =[c^{n-|S\cap Q|}]_x .
\]
Here $\E b_S b_Q$ averages over the auxiliary trials. The same
pairing estimate holds with an extra factor $M_{B_i}$ on one side.

The mean follows from $U^hT^h\doteq C^h$ for $h=n-|S|$.
For the pairing put $r=|Q\setminus S|$, $s=|S\setminus Q|$ and
$l=n-|S\cup Q|\ge N/2$. Average the unshared variables first,
leaving $u=\widetilde U_A^rT^{l+r}x$ and $v=\widetilde U_A^sT^{l+s}x$.
For the common product $\mathcal R$ of $l$ dilations, substitution gives
\[
 \E\langle M_{B_i}^{\sigma}\mathcal R u,\mathcal R v\rangle
 =\langle M_{[l+\sigma]}u,v\rangle,\qquad \sigma=0,1,
\]
where $\sigma=1$ adds an independent draw in $B_i$. Indeed the
divisibility weight uses the full product, with multiplicities.
Replace $\widetilde U_A$ by $U$ in $u,v$. Their errors are independent
of the $l+\sigma$ remaining draws, so the moment estimate and
Cauchy--Schwarz give a negligible change. Sampling removes
$M_{[l+\sigma]}$ since $q_0(lb_A+b_{\max})\le\alpha L/8$.
Commutation and adjunction within $A$ give
\[
 \langle U^rT^{l+r}x,U^sT^{l+s}x\rangle
 \doteq\langle T^l C^r x,T^l C^s x\rangle
 \doteq\langle C^r x,U^lT^l C^s x\rangle
 \doteq[c^{l+r+s}]_x.
\]

Inclusion--exclusion recovers the disjoint events $B=Q$. Hence
\[
 \mathbf1_{|B|\le m}=\sum_{|Q|\le m}\sum_{S\subseteq Q}
 (-1)^{|Q|-|S|}b_S=\sum_S a_S b_S,\qquad \sum|a_S|\le3^n .
\]
For $\Xi(x)=\sum a_S z_S(x)$ it follows that
$\E_{\boldsymbol p}\Xi(x)\doteq\Phi(C)x$ and
$\|\Xi(x)\|_\Omega^2\doteq[\Phi]_x$, since the indicator squares
to itself. For example, $N=2$ gives
$\Xi=z_{\{1\}}+z_{\{2\}}+z_{\{3\}}-2z_\varnothing$ and
$\Phi=3c^2-2c^3$. Put $\Xi_i=\widetilde U_{B_i}\Xi$.
Jensen and the pairing with $M_{B_i}$ give
$\|\Xi_i(x)\|_\Omega^2\le\|x\|^2+\epsilon$, $\epsilon\doteq0$.
By the moment bound $\E_{\boldsymbol p}\Xi_i(f)\doteq\widetilde U_{B_i}y_A$.

For $i>j$ commute the unrestricted large dilations past the random
ones before cutting. The same moment estimate now applies to the
cuts of $\widetilde U_A^r\widetilde U_{B_i}$ and
$\widetilde U_A^s\widetilde U_{B_j}$ under the $l$ common draws.
Write $U_i,T_i$ for the grid operations in $B_i$. Sampling and
successive adjunctions give
\begin{align*}
 \langle\Xi_i(x),\Xi_j(f)\rangle_\Omega
 &\doteq\sum_{S,Q} a_S a_Q
 \langle U^r U_i T^{l+r}x,U^s U_j T^{l+s}f\rangle
 \doteq\langle x,G\rangle,\\
 G&=\sum_{S,Q}a_Sa_Q U^{l+r} T_i T^r U^s U_j T^{l+s}f .
\end{align*}
To check the grids, put $V_j=U^s U_j T^{l+s}f$ and start $x$ on
a grid of exponent at least $k$. After moving $h\le r$ descents,
the two entries $U^{r-h}U_i T^{l+r}x,T^h V_j$ have exponents at least
$k+(l+h)a-2b_i-\Delta$ and $k+(l+h)a-2b_j-\Delta$.
Both exceed $2C_3 b_{\max}$ since $la\ge Na/2\ge50C_3b_{\max}$.
Move $U_i$ across, retaining the full output grid of $T_i$ outside
this pairing. After moving $h\le l+r$ ascents, the entries
$T^{l+r-h}x,U^h T_i T^r V_j$ have lower bounds $d_h$ and
$d_h+b_i-2b_j$, where $d_h=k+(l+r-h)a-\Delta>2C_3b_A$.
Since $b_i\ge4b_j$ and $b_j\ge4K$, the final exponent on the
right is at least $k+b_i-2b_j-\Delta\ge K$. Across bands we have
commuted only the unrestricted dilations.

Fix these outputs from $f$ alone. The total absolute weight is at
most $9^n$, so $G$ has coefficient bound $2D\,9^n\le D e^{k^{.012}/2}$.
Each term costs $2(l+r+s)\le3N$ narrow and two large operations.
Thus $G$ is supported in $\mathcal J_0$, giving the preliminary
bound $\|G\|\ll 2D\,9^n\le e^{O(k^{.15})}$. This suffices for the
error estimates. Starting with $x=G$ on grid $K$ still uses fewer
than $40N$ narrow and six large operations along each path from $f$.
Taking $x=G$ and applying
Cauchy--Schwarz gives $\|G\|^2\le(\|G\|+o(1))(1+o(1))+o(1)$,
so $\|G\|\le2$. For $x=f$ the projection estimate now bounds each
cross term by $O(k^{-.002})$. Jensen yields
\[
 \|\mathcal L y_A\|^2\le\left\|J^{-1}\sum_i\Xi_i(f)\right\|_\Omega^2+
          \epsilon\ll J^{-1}+k^{-.002}.
\]

\subsection{Proof of Theorem~\ref{thm:propagation} and Proposition~\ref{prop:terminal}}
The averaged return formula and Cauchy--Schwarz on $\mathcal J_0$ give
$|\langle V-Z,\eta\rangle|\ll J^{-1/2}+(\log k)^{-1/2}$.
In full steps $\log D\le k^{.020}+2k^{.016}\le K^{.020}$
and $\log K\ge1.00005\log k$, so errors sum geometrically.
At most one shortened step leaves a test of norm $\le1$ at $k_*$
with coefficient bound $\exp(2k_*^{.020})$. The extra step gives
Theorem~\ref{thm:propagation} since $\log D\le2k_*^{.020}+2k_*^{.016}$.

For Proposition~\ref{prop:terminal} use the test at $k_*$ as $f$ in the
averaged return formula. Put $W_A=T^N R(C)f$. The grid and support
bounds give the lengths and supports in
Proposition~\ref{prop:terminal}, with coefficient cost $e^{O(N)}$.
The support of $y_A$ outside $\mathcal I$ has mass $O(k_*^{.51}/L)$.
Hence
$\langle y_A,\eta\rangle
=\langle\widetilde U_A^N W_A,\eta\mathbf1_{\mathcal I}\rangle+o(1)
=\langle W_A,f_A\rangle+o(1)$
by exact adjunction and even $N$. The moment bound suffices for
this long product. Sampling at the terminal step involves at most
two primes.\hfill$\square$

\section{Logarithmic phases on a multiplicative rectangle}\label{sec:rectangle}
Put $R=E_{.04}$. We use the four-corner argument of Matom\"aki,
Shao, Tao and Ter\"av\"ainen \cite[\S6]{MSTT}. Splitting the $N$ primes in
Proposition~\ref{prop:terminal} into two equal groups gives the
long factors needed to work on a single rectangle.

\begin{proposition}\label{p:rectangle}
Let $I=(z,z+H]$, $z,H\in\N$, and $1\le W=z/H\le X^2$. Let $f$
be a sum of $R^{O(1)}$ Dirichlet convolutions $c_1*c_2$ with
coefficients bounded by $R^{O(1)}$. For each convolution suppose
$\operatorname{supp}c_1\subset(A,2A]$, $A'=z/A$ and
$\min(A,A')\ge X^{10(d+1)}$. Suppose that for some atom and
some interval $J\subseteq I$,
\[
 \left|\sum_{n\in J}f(n)F(g(n)\Gamma)\right|\ge HR^{-O(1)}.
\]
Then there are an interval $J'\subseteq J$, an integer
$1\le q\le R^{O(1)}$, a residue $a\bmod q$ and a real $t$ with
$|t|\le R^{O(1)}W^{d+1}$ such that
\[
 \left|\sum_{\substack{n\in J'\\ n\equiv a\bmod q}}f(n)n^{it}\right|
 \ge HR^{-O(1)}.
\]
The exponents in the conclusion may depend on those in the hypotheses.
\end{proposition}
\begin{proof}
Summing $H/u+1$ over $A<u\le2A$ gives
$\sum_I|f|\le HR^{O(1)}$ since $A/H=W/A'$. Apply the factorization
in Section~\ref{sec:separation} at length $H$ to write
$g(z+x)=e_0(x)b(x)\gamma(x)$, with base $R$, precision exponent
$A_0$, output $M$ and middle group $B$. The powers of $M$ below are
independent of $A_0$. Split $J$ by the period of $\gamma\Gamma$ and
freeze $e_0$ on $\lceil M^C\rceil$ equal subintervals. By BCH the
pointwise error is at most $M^{-C+O(1)}$. Choose $C$ large enough to
retain half the original correlation. On one subinterval and one
residue class of modulus $M^{O(1)}$ we obtain
\[
 \left|\sum f(n)V(b(n-z))\right|\ge HM^{-O(1)},\qquad
 V(y)=F(hyr\Gamma),
\]
where $h$ is fixed and $r$ is rational. As in Lemma~\ref{l:haar}
use a scaled lattice on $B$ with polynomial heights and displacement
bounds. Adapt the basis also to the commutator algebra by extending
bases of its intersections with the layers.

Average $V$ on the compact $[B,B]$-fibres over the horizontal torus.
Left translations preserve the fibre probabilities by normality,
so a linear section gives the same type of displacement bound for
the average. If the average retains half the last lower bound,
approximate it by product Fej\'er means of order a large power of $M$.
The kernel of order $m$ has first absolute moment $O(\log(2m)/m)$
by the sine formula. Using the bound on $\sum_I|f|$ and choosing
one of the $M^{O(1)}$ Fourier terms, we retain a bound $HM^{-O(1)}$
with $V(y)=e(\eta(\log y))$ for a horizontal character of polynomial
height. Otherwise subtract the fibre average. We then have the same
bound with a function $V$ of mean zero on each fibre. Both reductions
apply to the entire sum of convolutions.

\emph{The four corners.}
Choose one convolution retaining the bound. Absorb one pair of
residue classes giving the required product class into its coefficients.
Partition $(A,2A]$ and $(A'/2,2A']$ into intervals of lengths
comparable to $U=A/(WT_0)$ and $U'=A'/(WT_0)$, where $T_0=M^{C_0}$.
Products vary by $O(H/T_0)$ on each rectangle. Rectangles crossing
the endpoints of the chosen interval contribute at most
$M^{O(1)}(H/T_0+A)$ by counting the second variables for each first
variable. The exponent here is independent of $C_0$. Take $C_0$
large. There are $O(H)$ interior pairs in total, so some rectangle
has a weighted average of modulus at least $M^{-O(1)}$.
Apply Cauchy--Schwarz first in $u$ and then, after expansion, in
$(v,v')$. With independent copies $u_1,u_2$ and $v_1,v_2$ this gives
\[
 \E\Psi(p)\ge M^{-O(1)},\qquad
 p=\big(b(u_i v_j-z)\big)_{i,j=1,2},\quad
 \Psi(y)=V(y_{11})\overline{V(y_{12})V(y_{21})}V(y_{22}).
\]
Apply Section~\ref{sec:separation} and Lemma~\ref{l:haar} to $p$
in $B^4$, using layer $\lceil j/2\rceil$ at level $j\ge1$ since the
substitution doubles the degree. Take as base a power of $M$
covering the structure heights and choose the precision to cover
the tests, denominators and lower bound. Every side exceeds every
fixed power of $M$. Some translated Haar integral over the resulting
middle group $K$ is therefore nonzero.

\emph{Horizontal relations.}
Write $\mathfrak b=\log B$. By minors the annihilator of
$\log K+[\mathfrak b^4,\mathfrak b^4]$ has a basis of height
$M^{O(1)}$. Applying a basis element $(\eta_{ij})$ to $\log p$ gives
\[
 \sum_{ij}\eta_{ij}(\log b(u_i v_j-z))=S+Q,
\]
where $S$ is polynomially bounded on the real box and $Q$ has
polynomial denominator. Both have degree at most $2d$ and the
translation from the corner is integral. Suppose a column sum $\xi$
is nonzero. Set $u_1=u_2=u$ and fix the other column's variable at
an integer. With $P(n)=\xi(\log b(n-z))$ we obtain
\[
 P(uv)=S(u,v)+Q(u,v)+P_1(u)+P_2(v),\qquad P_2=0.
\]
A nonzero row sum gives the same identity with the scales interchanged.
In coordinates $u/A,v/A'$ the sides have size $\asymp1/(WT_0)$
and lie a bounded distance from the origin. Interpolation gives, for
$i+j>0$,
\[
 |[u^iv^j]S|\le M^{O(1)}W^{2d}A^{-i}(A')^{-j}
 \le M^{O(1)}X^{4d-10(d+1)}.
\]
Since $P(uv)$ contains only diagonal terms, the off-diagonal mixed
coefficients of $Q$ are negatives of those of $S$. Rational spacing
forces them to vanish, as it does the pure $v$ coefficients when
$P_2=0$. Subtract the positive-degree diagonal part $Q_0(uv)$ of $Q$
from $P(uv)$ and put $D=P-Q_0$. Now
$|uD'(uv)|=|\partial_v S|\le M^{O(1)}/U'$.
For fixed $u$ the products cover an interval of length $\asymp H/T_0$.
Interpolation gives $|D'|\le M^{O(1)}/H$ throughout $I$ and hence
$|[x^j]D(z+x)|\le M^{O(1)}H^{-j}$ for $j>0$.
The form $\xi$ extends by minors and is nonzero on some original
grade of $b$. Since $z$ is integral, $Q_0(z+x)$ still has polynomial
denominator. This contradicts the coefficient separation condition
for $b$ once $A_0$ exceeds the fixed exponents above.

Thus all row and column sums vanish, first on the basis and then
on the entire annihilator. Every relation has the form
$(\xi,-\xi,-\xi,\xi)$. It follows that $K$ projects onto each triple
of coordinates. Indeed, a proper projection would give a nonzero
horizontal relation supported on that triple, since surjectivity
on the abelianization implies surjectivity by iteration down the
lower central series. Number the corners in row order. Lift
$(1,1,x)$ and $(1,1,y)$ on triples $124$ and $134$, respectively.
Their commutator is supported at the fourth corner and equals
$[x,y]$ there. Thus $K$ contains $[B,B]$ in that coordinate.
By normality this invariance persists under translation. Given the
first three entries and the fourth torus coordinate, the conditional
law is Haar probability on the remaining fibre. To see this, impose
invariance first for a countable dense subgroup and then use
continuity. The nonzero integral excludes the case of fibre mean zero.

\emph{The remaining phase.}
For a character the nonzero integral forces
$(\eta,-\eta,-\eta,\eta)$ to annihilate $\log K$. Fix $u_2,v_2$ at
integers. We get the identity for $P(n)=\eta(\log b(n-z))$ above,
now with both pure terms. After the same diagonal subtraction set
$\Theta(n)=nD'(n)$. Mixed differentiation eliminates the pure terms
and gives
\[
 |\Theta'(uv)|=|\partial_u\partial_v S|\le M^{O(1)}/(UU')
 \le M^{O(1)}W^2/z.
\]
Extend to $I$ as before, then to $[0,z]$ at an additional cost
$O_d(W^{d-1})$ by degree. Since $\Theta(0)=0$,
$\tau=\Theta(z)$ satisfies $|\tau|\le M^{O(1)}W^{d+1}$. On $I$ the
first bound gives
\[
 |(D(n)-\tau\log n)'|=|\Theta(n)-\Theta(z)|/n\le M^{O(1)}/H.
\]
Return to the character sum for the entire $f$. Split by the denominator
of $Q_0$ and apply partial summation against $e(D-\tau\log)$, whose
variation is $M^{O(1)}$. This gives the assertion with $t=2\pi\tau$.
\end{proof}

\section{The arithmetic input}\label{sec:arith}

We construct the function $\eta$ in Proposition~\ref{prop:terminal}
and prove the two estimates at the end of Section~\ref{sec:terminal}.

\subsection{Regularization of the twisted Dirichlet series}

Put $D=E_{.06}$, $Y=E_{.45}$, $u=1/\log Y$, $\rho=L^{-.72}$,
$\eta_0=L^{-.21}$, $c=1+1/L$ and $T=X^{2d+6}$.
For a character $\chi$ modulo $Q\le D^2$ write $J_\chi(s)=1/L(s,\chi)$.
Consider the two regions
\[
 \Re s\ge1-20\varepsilon,\qquad |\Im s|\le V,\qquad
 (\varepsilon,V)=(\rho,4T),\ (\eta_0,10).
\]
For $10\le|\Im s|\le4T$, Khale \cite[Theorem~1.1]{Khale} gives
holomorphy of $J_\chi$ in a strip of width
$\gg(L^{.06}+L^{2/3}(\log L)^{1/3})^{-1}$ for $Q\ge3$.
This width exceeds $20\rho$ for large $X$. For $Q=1,2$ we use the
principal character modulo three, since $|1-p^{-s}|\asymp1$ for
$p=2,3$ and $\Re s\ge1/2$. For $|\Im s|\le10$, apply
\cite[Theorem~11.3 and Corollary~11.10]{MV} with conductor bound
$D^2$ and use $\eta_0\log D=o(1)$. Thus in the union of the regions
there is at most one pair $(\chi^*,\beta_0)$ with $\chi^*$ primitive
and $J_{\chi^*}$ singular at $\beta_0$. For such a pair the pole
is simple, $\beta_0$ is real and $\chi^*$ is real and nonprincipal. Passing to an
induced character merely changes Euler factors invertible in $\Re s>0$.

Fix $|t|\le V-1$. On the disk of radius $12\varepsilon$ about
$1+4\varepsilon+it$ put $f(s)=L(s,\chi)$, with the following changes
when $|t|\le1$. Multiply by $s-1$ for a principal character and
divide by $s-\beta_0$ if $J_\chi$ has a pole at $\beta_0$.
Then $f$ is holomorphic, nonvanishing and $|f|\le L^{O(1)}$.
Indeed, for $1-20\rho\le\sigma=\Re s\le1$ and $v=|\Im s|\ge3$,
\cite[Lemma~5.1 and (2.4)]{Khale} and \cite[Theorem~1]{Ford} give
\[
 |L(s,\chi)|\ll Q^{1-\sigma}
 \big(v^{O((1-\sigma)^{3/2})}(\log v)^{2/3}+\log(2Q)\big).
\]
Here $\rho^{3/2}\log T+\rho\log D=o(1)$. Elsewhere on the disk
$W=Q(2+v)$ satisfies $W^{1-\sigma}\ll1$, so partial summation with
the period mean $m_\chi$ gives the required bound from
\[
 L(s,\chi)=\sum_{n\le W}\chi(n)n^{-s}
 +m_\chi W^{1-s}/(s-1)+O(Q(1+|s|)W^{-\sigma}).
\]
Within $\varepsilon$ of $\beta_0$, bound the quotient by its maximum
on $|s-\beta_0|=\varepsilon$ using the same estimate there.
At the center, Euler products give $|L|\ge1/\zeta(1+4\varepsilon)
\gg\varepsilon$, hence $|f|\ge L^{-O(1)}$. Apply Harnack's inequality
to $C\log L-\log|f|$ for large $C$ on radius $9\varepsilon$,
then the interior gradient estimate on radius $8\varepsilon$.
On the latter disk,
$|1/f|\le L^{O(1)}$ and $|f'/f|\ll\varepsilon^{-1}\log L$.

Select the pair $(\xi,\beta)=(\chi^*,\beta_0)$ if it exists and satisfies
$\operatorname{cond}(\chi^*)\le D$ and $0<\delta=1-\beta_0<\rho$.
In this case, omitting the Euler factors at $p\le Y$, write
\[
 Z(s)=\zeta_{>Y}(s),\qquad M(s)=L_{>Y}(s,\xi)/Z(2s)
 =\prod_{p>Y}(1+\xi(p)p^{-s})\quad(\Re s>1).
\]
For real $s\in[\beta,1+3u]$ we have, by continuation,
\[
 (s-1)Z(s)\asymp u,\qquad M(s)/(s-\beta)\asymp1/u .
\]
Indeed $Z(1+u),M(1+u)\asymp1$ by Mertens' estimate
$\sum_{p>Y}p^{-1-u}\ll1$. The logarithmic derivatives of the two
regularized functions are
$O(\eta_0^{-1}\log L+\sum_{p\le Y}(\log p)/p)=O(1/u)$
by the wider disk estimate, since $\delta<\rho=o(u)$, $u=o(\eta_0)$
and $p^u\le e$ for deleted primes. Integrate over distance $O(u)$.

Define $h$ completely multiplicatively by $h(p)=-1$ for $p\le Y$
and $h(p)=\xi(p)p^{-\delta}$ for $p>Y$. For related models of
$\mu$ and $\Lambda$ see \cite[Definition~2.1]{TTMobius}. Set
\[
 C=(M'(\beta)\operatorname{Res}_{s=1}Z(s))^{-1}\asymp1,\quad
 h_0=Ch,\quad g=\lambda-h,\quad \eta=g_*=\lambda-h_0=g+(1-C)h .
\]
If no character is selected, put $h=h_0=0$, $g=g_*=\eta=\lambda$
and omit the term involving $\xi$ below. For $\psi\bmod q$, $q\le D$,
the Dirichlet series of $g_*\psi$ is
\[
 F_\psi(s)=\prod_{p\le Y}(1+\psi(p)p^{-s})^{-1}
 \left(\frac{L_{>Y}(2s,\psi^2)}{L_{>Y}(s,\psi)}
                    -C L_{>Y}(s+\delta,\xi\psi)\right).
\]
We claim that $F_\psi$ is holomorphic and $\ll L^{O(1)}$ for
$1-\rho/2\le\Re s\le c$, $|\Im s|\le3T$. Every pole of
$J_\psi$ other than the selected one stays at distance $\ge\rho/2$. If $\xi$ was selected, $\xi\psi$
has modulus $\le D^2$ and is principal exactly when $\psi$ is
induced by $\xi$. In this case the parentheses reduce to
$1/M(s)-CZ(s+\delta)$ since $q<Y$. The residues at $\beta$
cancel by the choice of $C$. The disk estimates apply outside
$|s-\beta|<\rho/4$ and on its boundary, with the finite factors
costing $\exp(O(\sum_{p\le Y}1/p))$. The maximum principle gives the
bound inside.

\subsection{The sign relation and the original blocks}

If no character is selected, $g_*(pm)+g_*(m)=0$ and $h_0=0$.
Otherwise let $\E_c$ denote expectation under the probability
$m^{-c}/\zeta(c)$. This dominates $1/(mh_{\mathcal I})$ up to a constant
for $m\le X^3$ and makes the prime valuations independent. The estimates
for $Z$ and $M$ give
\begin{align*}
 \E_c|h|^2&=Z(c+2\delta)/Z(c)\ll(1+\delta L)^{-1},\\
 \sum_{p\le X}|1+h(p)|^2/p
 &\ll\sum_{p>Y}(1+h(p))p^{-c}
 \ll\log(Z(c)M(c+\delta))\ll\log(2+\delta L).
\end{align*}
Indeed $p^{c-1}\le e$ up to $X$, and each local logarithm is
$\int_{-1}^{h(p)}(p^c+x)^{-1}dx\ge(1+h(p))p^{-c}/2$.
Since $g_*(pm)+g_*(m)=-C(1+h(p))h(m)$, the sum in the prime
hypothesis of Section~\ref{sec:framework} is
$O(\log(2+\delta L)/(1+\delta L))=O(1)$. The same holds for $g$
with multiplier one.

Let $\mathcal L$ be harmonic probability on $\mathcal I$.
For fixed nonnegative integer shifts $t_1,\ldots,t_r$ with at least
one occurring exactly once, we claim that
$\mathcal L(\prod_i h(n+t_i))=o(1)$.
Along any sequence with a selected $\xi$, its conductor tends to
infinity by nonvanishing at one. Hence so does its largest odd prime
factor $P$. Indeed, by lifting square roots, units congruent to one
modulo an odd prime or modulo eight at two are squares locally.
Thus the odd part of the conductor is squarefree and its $2$-part
divides eight. Write $\xi=\chi_P\xi_0$ with $\chi_P$ quadratic
modulo $P$ and $\xi_0$ of conductor coprime to $P$.
Away from multiples of $P$, whose omission costs $O_r(1/P)$,
$h=\chi_P f$ where $f$ is completely multiplicative,
$f(p)=-\chi_P(p)$ for $p\le Y$, $p\ne P$, and
$f(p)=\xi_0(p)p^{-\delta}$ otherwise.

Telescoping at prime powers gives
\[
 f(m)=m^{-\delta}\sum_{b\mid m}a_b\xi_0(m/b),\qquad
 a_{p^j}=(p^\delta f(p))^{j-1}(p^\delta f(p)-\xi_0(p)),
\]
with $a$ multiplicative and supported on products of primes $\le Y$
other than $P$. For $B(m)=\sum_{b\mid m}|a_b|b^u$,
\[
 \mathcal L(B(n+t_i)^r)\ll\E_c B^r
 \le\prod_{p\le Y}\left(1+\sum_{j\ge1}
 (2j+1)^r p^{-j(c-2ur)}\right)\le L^{O_r(1)}
\]
since $n+t_i\sim n$ and $B(p^j)\le(2j+1)p^{2uj}$. Each local
factor is $1+O_r(1/p)$ as $u=o(1)$ and $p^u\le e$ for $p\le Y$.
Each divisor tail beyond $U=X^{\alpha/(8r)}$ is bounded by $U^{-u}B(m)$.
Thus truncating the products with or without $\chi_P$ costs
$O(U^{-u}L^{O_r(1)})=o(1)$ by H\"older.
The divisibility conditions and $\xi_0$ values have period dividing
$\operatorname{cond}(\xi_0)\prod_i b_i$, coprime to $P$.
Including $\chi_P$, the joint periods are $\le DU^r$.
Replacing periodic products by complete means costs
$O(DU^{4r}X^{-\alpha})=o(1)$ by partial summation against
$n^{-1}\prod_i(n+t_i)^{-\delta}$, since $|a_b|\le b^2$
and there are $\le U^r$ tuples. The Chinese remainder theorem
factors the complete means. Restoring the divisor sums gives, with
$p=P$ and $D_0(z)=\prod_i(z+t_i)$,
\[
 \mathcal L\Big(\prod_i h(n+t_i)\Big)=
 \E_{z\in\mathbb F_p}\chi_P(D_0(z))\,
 \mathcal L\Big(\prod_i f(n+t_i)\Big)+o(1).
\]

Since $|f|\le1$, qualitative cancellation in the character sum suffices.
Fix a sign $\epsilon$ and an integer $m\ge1$. Put $b=(r+2)m^2$,
$e=(p-1)/2$. Over $\mathbb F_p$ seek a polynomial
\[
 W=\sum_{i=0}^b\sum_{j=0}^m\sum_{k=0}^1
         a_{ijk}z^{i+pj}D_0^{ke}
\]
vanishing to order at least $2m$ wherever $D_0^e=\epsilon$.
For $0\le l<2m$ impose $\sum a_{ijk}z^j\epsilon^k P_{ikl}=0$
identically, with $P_{ik0}=z^i$ and
$P_{ik,l+1}=D_0P'_{ikl}+(ke-l)D_0'P_{ikl}$.
These conditions force $D_0^l W^{(l)}=0$ there by $z^p=z$.
Since $\deg P_{ikl}\le b+l(r-1)$ there are at most
$2m(b+m+1)+2rm^2<2(b+1)(m+1)$ linear conditions.
A nonzero solution gives $W\ne0$ for large $p>2b+1$.
Indeed the exponents $i+pj$ are distinct. At the simple root of $D_0$
given by the shift occurring once, Frobenius puts the orders of the
nonzero parts for $k=0,1$ modulo $p$ in the disjoint ranges
$[0,b]$ and $e+[0,b]$. Since $2m<p$, each sign occurs at most
$(b+pm+re)/(2m)$ times by degree. Both upper limiting proportions
are at most $1/2+r/(4m)$. Let $m$ grow and use the bound $r$ on
the number of roots to obtain the claim.

Consequently $J^{-1}\sum_{j\le J}z_jh(n+j)$, $|z_j|\le1$, has absolute
$2m$-th moment $O_m(J^{-m})+o_{J,m}(1)$ uniformly, since only
$O_m(J^m)$ tuples have no shift occurring once. For $V$ of coefficient
bound one on complete $H$-blocks in $\mathcal I$, translate both factors
of $\langle V,h_0\rangle$ by $j\le J$ and average. Changes in the
weights and endpoints cost $O(JX^{-\alpha})$. The last $J$ positions
of the blocks have mass $\le J/H$ by monotonicity.
On the remaining windows translated atoms are atoms in $j$.
Apply the covering estimate of Section~\ref{sec:covering} with $q=2m$.
Taking upper limits first in $X$ and then in dyadic $H$ gives
$O_m(J^{(A-m)/(2m)}+J^{-1})$. Fix $m>A$ and let $J\to\infty$.
Thus $\langle V,\lambda-\eta\rangle=o(1)$.

\subsection{Fourier inversion at two scales}

For $|a_n|\le M$ write $D_a(s)=\sum a_nn^{-s}$ and
$K_J(w)=\int_J x^w\,dx/x$. For a real interval $J\subset[1,X^{O(1)}]$
and $0\le b\le c=1+1/L$,
\[
 \sum_{n\in J}a_nn^{-b+it}
 =\int_{-T}^T K_J(c-b+iv)D_a(c+i(v-t))\frac{dv}{2\pi}
 +O\Big(M\sum_{y\in\partial J}y^{-b}(1+yL/T)\Big).
\]
Indeed, for $b<c$ apply Fourier inversion to
$e^{-(c-b)x}\mathbf1_{x>0}$ at $x=\log(y/n)$.
Subtract the endpoint formulas before taking $b\uparrow c$,
absorbing half weights in the error. Integration by parts for
$|x|>1/T$ gives error $O(y^{c-b}n^{-c}/(1+T|x|))$ per unit coefficient.
For $|x|\le1/T$ replace $e^{ivx}$ by one at cost $O(T|x|)$ in
the kernel, leaving a bounded integral. Separate the nearest integer,
sum harmonically for $n\asymp y$ and use $\zeta(c)\ll L$ elsewhere.

Fix a terminal band $A$. Put $R=E_{.04}$, $c_0=r_A^{*(N/2)}$ and
$b_0=(g_*\mathbf1_{\mathcal I})*c_0$, so $f_A=c_0*b_0$.
All three functions are $R^{o(1)}$ in modulus. Their supports have
logarithms $\le L+Na+Nk_*^{.5}\le2Na$, allowing at most $2N$ prime
factors from $A$ with multiplicity. There are at most $(2N)^N$
ordered extractions, with $N\le k_*^{.008}$ and $s_A\gg1/k_*$
by Section~\ref{sec:transport}. Split $c_0$ into $O(L)$ dyadic
pieces $(U,2U]$. On occupied blocks $(z,z+H]$ of $W_A$, the lengths
and supports in Proposition~\ref{prop:terminal} give
\[
 X^{\alpha/2}\le W=z/H\le X^2,\qquad \min(U,z/U)\ge X^{10(d+1)}
\]
since $\log H=Na+o(L)$, $\log U=Na/2+o(L)$ and $Na\sim100(d+1)L$.

For $r\bmod q$, $q\le R^{O(1)}$, put $\ell=(r,q)$.
Since primes in $A$ exceed $q$, the factor from $\mathcal I$
must be $\ell m$ on this class. As $\ell\le q<Y$,
$g_*(\ell m)=\lambda(\ell)g_*(m)$. Thus for
$a_n=f_A(n)\mathbf1_{n\equiv r\ (q)}$, $D_a(s)$ is the average of
$\overline{\psi(r/\ell)}\lambda(\ell)\ell^{-s}G_\psi(s)P_\psi(s)^N$
over characters modulo $q/\ell$ by orthogonality on the unit class
$r/\ell$ (including modulus one), where
\[
 G_\psi(s)=\sum_{\ell m\in\mathcal I}g_*(m)\psi(m)m^{-s},\qquad
 P_\psi(s)=\sum_{p\in A}r_A(p)\psi(p)p^{-s}.
\]

For $s=c+iv$, $|v|\le2T$, we have $G_\psi(s)\ll E_{.13}^{-1}$.
Indeed apply inversion with $b=c$, $t=-v$ on
$J=[X^\alpha/\ell,X/\ell]$ and move the line for
$K_J(w)F_\psi(s+w)$ to $\Re w=1-\rho/2-c$.
There $|wK_J(w)|\le2X^{-\alpha\rho/4}$ since $\min J\ge X^{\alpha/2}$.
On the horizontal segments $K_J(w)\ll1/T$. Integrating $1/|w|$
on the new vertical line costs $O(\log(T/\rho))$. Including endpoint
errors gives $L^{O(1)}(e^{-\alpha L^{.28}/4}+1/T)$.

Also $\int_{-2T}^{2T}|P_\psi(c+iv)|^N\,dv\le R^{o(1)}$.
Indeed $P_\psi^{N/2}$ has coefficients $c_0(m)\psi(m)$.
Each dyadic piece contributes $R^{o(1)}(T/U+\log(2U))$ in mean square
by bounding off-diagonal integrals by $4U/|m-m'|$.
Apply Cauchy--Schwarz over the pieces and use $U>T$.

Apply inversion again with $b=0$ on any $J\subseteq(z,z+H]$ and
$|t|\le X^{2d+3}$. Since $|K_J(c+iv)|\ll H$ and $|v-t|\le2T$,
\[
 \Big|\sum_{n\in J}a_nn^{it}\Big|
 \ll R^{o(1)}(HE_{.13}^{-1}+1+zL/T)\ll_B HR^{-B}
\]
for every fixed $B$. As $R^{O(1)}W^{d+1}\le X^{2d+3}$,
Proposition~\ref{p:rectangle} with $\overline F$ bounds the
unweighted atom pairings by $HR^{-2}$. Partial summation and the
coefficient bound $R^{o(1)}$ give $O(R^{-2+o(1)}H/z)$ per block
in harmonic weight. By disjointness $\sum H/z\ll L$. Dividing by
$h_{\mathcal I}$ gives $\langle W_A,f_A\rangle=o(1)$ uniformly in
$A$. Together with Proposition~\ref{prop:terminal} and the bound on
the original blocks this proves Theorem~\ref{thm:local}.\hfill$\square$

\section{Ergodic components and fixed shifts}\label{sec:dynamics}

\subsection{From blocks to nilsystem factors}
\begin{proof}[Proof of Theorem~\ref{thm:hk}]
Fix $\nu_{N_i}\to\nu$. On a connected simply connected nilpotent
Lie group $G$ with lattice $\Gamma$, let $P$ range over Lie algebra
polynomials of degree at most $D\ge1$. For Lipschitz $|F|\le1$ on
$G/\Gamma$ put
\[
 D_J(y)=\sup_P\left|\frac1J\sum_{j=1}^J
 a(S^jy)\overline{F(\exp(P(j))\Gamma)}\right|.
\]
Repeat each term of the lower central series $D$ times, starting
at index one. The resulting filtration is admissible since
$\lceil i/D\rceil+\lceil j/D\rceil\ge\lceil(i+j)/D\rceil$,
and its first $D$ terms equal $G$. Thus every $\exp P$ above is
among the polynomials in Theorem~\ref{thm:local}.

For fixed dyadic $H$ and fixed $J$, discard windows $n+[J]$ outside
or crossing the boundary of $[X^\alpha,X]$ at cost $\alpha+o(1)$,
replace $1/n$ by $1/(n+j)$ with relative error $O(JX^{-\alpha})$
and omit at most two partial $H$-blocks in each remaining window.
The translated polynomial $P(m-n)$ is an admissible choice on every
complete block in that window. Each block occurs for at most $J$
values of $n$. Hence
\[
 \int D_J\,d\nu_X\le\alpha+2H/J+o(1)+
 \frac1{h_X}\sum_{B\in\mathcal B_H(X,\alpha)}
 \sup_u\left|\sum_{m\in B}\frac{\lambda(m)\overline{F(u(m)\Gamma)}}m\right|.
\]
For each $J$, $D_J$ depends only on the first $J$ positive
coordinates and is continuous. Let $X=N_i\to\infty$, then
$J\to\infty$, then $H\to\infty$ through powers of two and finally
$\alpha\downarrow0$. By Theorem~\ref{thm:local} and Fatou's lemma,
\[
 0\le \int\liminf_{J\to\infty}\left(\int D_J\,d\eta\right)d\tau_\nu(\eta)
 \le\liminf_{J\to\infty}\int D_J\,d\nu=0.
\]
We can take one conull set for all models, degrees and continuous
$|F|\le1$. Indeed, in Mal'cev bases \cite[\S2]{GT}
the lattice is given by integral ordered coordinates. Those of
$[\exp(sX_i),\exp(tX_j)]$ are polynomials integral on integer pairs,
so the $st$ coefficients giving $[X_i,X_j]$ are rational.
The structure constants and the lattice coordinates determine the
model, so there are only countably many up to isomorphism. Intersect
the conull sets for all degrees and a countable uniformly dense
family of Lipschitz functions on each model. Changing $F$ by at most
$\epsilon$ changes every $D_J$ by at most $\epsilon$.

Fix such an $\eta$. By \cite[\S4.6, (14) and Theorem~10.1]{HK},
functions on the nilsystem factors in the inverse limit are dense
in $L^2(\cZ_s(\eta))$ for each $s\ge1$. By continuous approximation
and scaling it suffices to test $a$ against $b\circ\pi$ for continuous
$|b|\le1$ on a nilsystem factor $\pi:Y\to K/\Lambda$ with translation
$u$. The group $K$ need not be connected. Its identity component
$K^0$ has open connected orbits, finitely many by compactness.
By linearity take $b$ supported on one orbit $C=K^0x\Lambda$ of period $r$.
Identify $C$ with $G/\Gamma$ for the simply connected cover $G$ of
$K^0$ and the inverse image lattice of $K^0\cap x\Lambda x^{-1}$.

Write $u^r=\exp(H)\gamma$ with $\gamma\in x\Lambda x^{-1}$.
Starting at $\exp(X_0)x\Lambda$, successive returns lift to
$\exp(X_m)$ where $X_{m+1}=\mathrm{BCH}(H,\operatorname{Ad}(\gamma)X_m)$.
Put $V_1=\operatorname{Lie}(K^0)$ and
$V_{i+1}=\sum_{g\in K}(\operatorname{Ad}(g)-I)V_i$.
The maps $z\mapsto gzg^{-1}z^{-1}$ have differential
$\operatorname{Ad}(g)-I$ at $1$. Long compositions are constant
by nilpotence, so the series terminates. Differentiating in $g$ gives
$[V_1,V_i]\subseteq V_{i+1}$. Thus $X_{m+1}-X_m\bmod V_{i+1}$
is polynomial in $X_m\bmod V_i$ by BCH. Successive summation gives
$X_m=P(m)$ of uniformly bounded degree.

Append the circle coordinate $j/r\bmod1$ to $P(j/r)$ and take
$F=b|_C\otimes\psi$ with continuous $0\le\psi\le1$, $\psi(0)=1$
and $\psi(l/r)=0$ for $1\le l<r$. This realizes
$\mathbf1_{r\mid j}b(\pi(S^jy))$ for almost every $y\in\pi^{-1}C$.
For $r=1$ take $\psi=1$. No choice of a lift has to be made
measurably, since $D_J$ is a pointwise supremum. Integrate over
$\pi^{-1}C$. Each term with $r\mid j$ has the same integral by
$S^r$-invariance of the restricted measure. Thus
\[
 \int D_J\,d\eta\ge\frac{\lfloor J/r\rfloor}{J}
 \left|\int a\,\overline{b\circ\pi}\,d\eta\right|.
\]
The left side has lower limit zero and the coefficient on the
right tends to $1/r$. Thus $a$ is orthogonal to every $\cZ_s(\eta)$
and hence to their increasing join.
\end{proof}

\begin{remark}
In particular, $(\HK{s})\Rightarrow(\HK{s+1})$ for every $s\ge1$.
Theorem~\ref{thm:hk} gives all orders on the same set of components
of full measure for each fixed $\nu$.
\end{remark}

\subsection{Averages over dilations of the shifts}
\begin{proof}[Proof of Proposition~\ref{prop:finite-chowla}]
Put $Tf=f\circ S$ and $\Delta_hf=\bar f T^hf$. First fix an
ergodic component $\eta$. Even for ergodic $T$, a power $T^b$ may
have nonconstant invariant functions. We keep the corresponding
projection in the two-term estimate.
For distinct integer slopes $b_j$ and $|f_j|\le1$ we claim
\[
 A_k(\mathbf b,\mathbf f):=\limsup_M\left|\frac1M\sum_{n=1}^M
 \int\prod_{j=1}^k T^{b_jn}f_j\,d\eta\right|
 \ll_{\mathbf b} R_{k-1}(f_1)\qquad(k\ge2),
\]
where $R_j(f)=\Unorm{f}{j}$ for $j\ge2$ and
$R_1(f)=\|P_bf\|_2$ for the $T^b$-invariant projection,
$b=b_1-b_2$. For $r\ne0$,
\[
 \limsup_H\frac1H\sum_{h=1}^H R_j(\Delta_{rh}f)^{2^j}
 \ll_{b,r} R_{j+1}(f)^{2^{j+1}} .
\]
For $j\ge2$ extend to all $|r|H$ shifts of the same sign and
use recursion, translation and conjugation invariance.
For $j=1$, cyclic Fourier inversion decomposes $\operatorname{ran}P_b$
into eigenspaces of $T$ with eigenvalues among the $|b|$th roots of
unity. The modulus of an eigenfunction is invariant and hence constant
by ergodicity. Two normalized eigenfunctions with the same eigenvalue
have invariant quotient, so each eigenspace has dimension at most one.
For a unit eigenfunction $e$ put $V=f\otimes\bar f$, $E=e\otimes\bar e$,
and let $P$ project onto the invariants of $T\otimes T$. Since
$\langle(T\otimes T)^h V,EV\rangle=|\langle T^hf,fe\rangle|^2$,
extending shifts and applying the mean ergodic theorem gives
\[
 \limsup_H\frac1H\sum_{h=1}^H |\langle T^{rh}f,fe\rangle|^2
 \le |r|\langle PV,E\,PV\rangle\le |r|\Unorm{f}{2}^4
\]
since $E$ is invariant and $\|PV\|_2^2=\Unorm{f}{2}^4$ by recursion.
Sum over the basis, using
$\langle\Delta_{rh}f,e\rangle=\langle T^{rh}f,fe\rangle$. Taking $e=1$, $r=b$ also gives
$R_1(f)^4=|\langle P_bf,f\rangle|^2\le |b|\Unorm{f}{2}^4$
by Cauchy--Schwarz applied to the ergodic averages.

The mean ergodic theorem gives $A_2\le R_1(f_1)$. For $k\ge3$
translate by $-b_kn$, remove $f_k$ by Cauchy--Schwarz and apply
van der Corput to the remaining product. With $r_j=b_j-b_k$,
\[
 A_k^2\le2\limsup_H\frac1H\sum_{h=1}^H
 A_{k-1}((r_j)_{j<k},(\Delta_{r_jh}f_j)_{j<k}).
\]
Since $r_1-r_2=b$, the projection in the induction hypothesis
does not change. Apply the power mean inequality with exponent
$2^{k-2}$ and the preceding recursion with $j=k-2$ to obtain
$A_k^2\ll_{\mathbf b} R_{k-1}(f_1)^2$.

Now let $k=d+2$ and return to the limiting measure $\nu$.
For each $t\in\N$, cylinder continuity gives
\[
 c(t)=\int\prod_{j=1}^k T^{th_j}a\,d\nu
 =\lim_i\frac1{h_{N_i}}\sum_{n=1}^{N_i}\frac1n
       \prod_{j=1}^k\lambda(n+th_j).
\]
Apply Tao and Ter\"av\"ainen \cite[Theorem~1.2(i)]{TTstructure}
with every function equal to $\lambda$, $x_i=\omega_i=N_i$ and the
same norm-one extension of the limit functional to $\ell^\infty$
for all $t$. Since each ordinary limit exists, the resulting sequence
is $c$. Thus $c$ is uniformly approximable by periodic functions.

Choose an approximant within $\epsilon$ and let $Q$ be its period.
On each component use $b_j=Qh_j$ and $f_j=T^{h_j}a$ in the estimate
for $A_k$. By the hypothesis and shift invariance of the seminorm,
$R_{k-1}(f_1)=\Unorm{a}{d+1}=0$ almost surely. Dominated convergence
over the components gives $M^{-1}\sum_{n=1}^M c(1+Qn)\to0$.
Since $|c(1+Qn)-c(1)|\le2\epsilon$ for every $n$, we obtain
$|c(1)|\le2\epsilon$. Let $\epsilon\downarrow0$. Under $(\HK{d})$,
every subsequence admits a further subsequence with convergent
empirical measures, so the full limit is zero.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:chowla}]
Apply Theorem~\ref{thm:hk} and the proposition for $k\ge3$.
For $k=2$ use the same proof with
$R_1(f_1)^4\le |b|\Unorm{a}{2}^4=0$ almost surely. The case $k=1$
follows from $\Unorm{a}{1}=0$. Since $h_N\sim\log N$ this proves
the claimed normalization. By invariance we can translate any finite
coordinate set into $\N$. For signs $\epsilon_j\in\{-1,1\}$ the
cylinder indicator is $2^{-k}\prod_j(1+\epsilon_j T^{h_j}a)$.
Every nonconstant term in its expansion has integral zero under every
limit measure. Thus every pattern has mass $2^{-k}$, which determines
the Bernoulli measure. Compactness gives convergence. Conversely,
convergence gives the correlations by continuity of cylinder functions.
\end{proof}


\begin{thebibliography}{99}
\small\raggedright
\setlength{\parskip}{0pt}
\setlength{\itemsep}{4pt plus 0.5pt}
\setlength{\parsep}{0pt}

\bibitem{LogConditional}
CaptainSude (repository maintainer), \href{https://github.com/CaptainSude/logarithmically-averaged-Chowla-conjecture/releases/tag/v1.0.0}{\emph{The logarithmically averaged Chowla conjecture}},
preprint, GitHub release v1.0.0, 12 December 2026.

\bibitem{Chinis}
J.~Chinis, \href{https://doi.org/10.1112/jlms.70479}{\emph{Siegel zeros and Sarnak's conjecture}},
J. Lond. Math. Soc. (2) \textbf{113} (2026), no.~3, e70479,
\arx{2105.14653v1}.

\bibitem{Chowla}
S.~Chowla, \emph{The Riemann Hypothesis and Hilbert's Tenth
Problem}, Mathematics and Its Applications, vol.~4, Gordon and Breach, New York, 1965.

\bibitem{Ford}
K.~Ford, \href{https://doi.org/10.1112/S0024611502013655}{\emph{Vinogradov's
integral and bounds for the Riemann zeta function}}, Proc. Lond. Math. Soc.
(3) \textbf{85} (2002), 565--633, \arx{1910.08209}.

\bibitem{FrantzLiouville}
N.~Frantzikinakis, \href{https://doi.org/10.19086/da.2733}{\emph{Ergodicity of
the Liouville system implies the Chowla conjecture}}, Discrete Anal.
(2017), Paper No.~19, 41~pp., \arx{1611.09338}.

\bibitem{FHLog}
N.~Frantzikinakis and B.~Host,
\href{https://doi.org/10.4007/annals.2018.187.3.6}{\emph{The logarithmic
Sarnak conjecture for ergodic weights}}, Ann. of Math. (2)
\textbf{187} (2018), no.~3, 869--931, \arx{1708.00677}.

\bibitem{GT}
B.~Green and T.~Tao, \href{https://doi.org/10.4007/annals.2012.175.2.2}{\emph{The quantitative behaviour of polynomial
orbits on nilmanifolds}}, Ann. of Math. (2) \textbf{175} (2012), no.~2,
465--540, \arx{0709.3562v6}.

\bibitem{GTerr}
B.~Green and T.~Tao, \href{https://doi.org/10.4007/annals.2014.179.3.8}{\emph{On the quantitative distribution of
polynomial nilsequences -- erratum}}, Ann. of Math. (2)
\textbf{179} (2014), no.~3, 1175--1183.
Expanded version with a further correction (2015), \arx{1311.6170v3}.

\bibitem{HK}
B.~Host and B.~R.~Kra, \href{https://doi.org/10.4007/annals.2005.161.397}{\emph{Nonconventional
ergodic averages and nilmanifolds}}, Ann. of Math. (2)
\textbf{161} (2005), no.~1, 397--488.

\bibitem{Khale}
T.~Khale, \href{https://doi.org/10.1093/qmath/haae010}{\emph{An explicit
Vinogradov--Korobov zero-free region for Dirichlet $L$-functions}},
Q.~J. Math. \textbf{75} (2024), no.~1, 299--332, \arx{2210.06457}.

\bibitem{MRTTZ}
K.~Matom\"aki, M.~Radziwi\l{}\l{}, T.~Tao, J.~Ter\"av\"ainen and T.~Ziegler,
\href{https://doi.org/10.4007/annals.2023.197.2.3}{\emph{Higher uniformity
of bounded multiplicative functions in short intervals on average}},
Ann. of Math. (2) \textbf{197} (2023), no.~2, 739--857, \arx{2007.15644}.

\bibitem{MSTT}
K.~Matom\"aki, X.~Shao, T.~Tao and J.~Ter\"av\"ainen,
\href{https://doi.org/10.1017/fmp.2023.28}{\emph{Higher uniformity of arithmetic functions in short intervals I.
All intervals}}, Forum Math. Pi \textbf{11} (2023), e29, 1--97.
Revised version (2024), \arx{2204.03754v4}.

\bibitem{MV}
H.~L.~Montgomery and R.~C.~Vaughan, \emph{Multiplicative number theory I. Classical theory}, Cambridge Studies in Advanced Mathematics \textbf{97},
Cambridge University Press, Cambridge, 2007.

\bibitem{TaoTwo}
T.~Tao, \href{https://doi.org/10.1017/fmp.2016.6}{\emph{The logarithmically averaged Chowla and Elliott
conjectures for two-point correlations}}, Forum Math. Pi
\textbf{4} (2016), e8, 36~pp., \arx{1509.05422}.

\bibitem{TaoEquiv}
T.~Tao, \href{https://doi.org/10.1007/978-3-319-55357-3_21}{\emph{Equivalence
of the logarithmically averaged Chowla and Sarnak conjectures}}, in
\emph{Number Theory -- Diophantine Problems, Uniform Distribution and
Applications}, Springer, Cham, 2017, 391--421, \arx{1605.04628}.

\bibitem{TT}
T.~Tao and J.~Ter\"av\"ainen,
\href{https://doi.org/10.5802/jtnb.1062}{\emph{Odd order cases of the
logarithmically averaged Chowla conjecture}}, J. Th\'eor. Nombres
Bordeaux \textbf{30} (2018), no.~3, 997--1015.

\bibitem{TTstructure}
T.~Tao and J.~Ter\"av\"ainen, \href{https://doi.org/10.1215/00127094-2019-0002}{\emph{The structure of logarithmically
averaged correlations of multiplicative functions, with applications
to the Chowla and Elliott conjectures}}, Duke Math. J. \textbf{168}
(2019), no.~11, 1977--2027, \arx{1708.02610v2}.

\bibitem{TTSiegel}
T.~Tao and J.~Ter\"av\"ainen, \href{https://doi.org/10.1112/jlms.12663}{\emph{The Hardy--Littlewood--Chowla
conjecture in the presence of a Siegel zero}}, J. Lond. Math. Soc. (2)
\textbf{106} (2022), no.~4, 3317--3378, \arx{2109.06291v2}.

\bibitem{TTMobius}
T.~Tao and J.~Ter\"av\"ainen, \href{https://doi.org/10.4171/JEMS/1404}{\emph{Quantitative bounds for Gowers
uniformity of the M\"obius and von Mangoldt functions}},
J. Eur. Math. Soc. \textbf{27} (2025), no.~4, 1321--1384, \arx{2107.02158v4}.

\bibitem{Vojdanovski}
V.~Vojdanovski, \href{https://hexagonmath.org/2612.02033v2}{\emph{Ordinary Chowla correlations of all orders}},
preprint, Hexagon 2612.02033v2, 14 December 2026.
\end{thebibliography}
\end{document}